\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=2.4cm,vmargin=2.2cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{upgreek}
\usepackage{booktabs}
\usepackage{enumitem}
\setlist{itemsep=1pt,parsep=1pt,topsep=3pt}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb{E}}
\renewcommand{\Pr}{\mathbb{P}}
\newcommand{\D}{\mathcal{E}}
\newcommand{\DD}{\mathcal{E}_2}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\sep}{\mathrm{sep}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\erfcx}{\operatorname{erfcx}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\mw}{\widehat m}
\newcommand{\sh}{\hat s}
\newcommand{\nb}{\bar\nu}
\allowdisplaybreaks[1]
\title{The meeting time of two random walks and Kemeny's constant}
\author{Sebastian Senge\\Independent Researcher}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $m(x,y)$ be the mean time until two independent copies of a finite irreducible reversible continuous-time Markov chain, started from $x$ and $y$, are in the same state. Let $K$ be Kemeny's constant, the mean time to reach an independent state with the stationary law $\pi$. The previous best bound is $m(x,y)\le\frac32K$, and it is an open question whether $m(x,y)\le K$ always holds. We prove the following for all $x$ and $y$.

For every chain $m(x,y)\le1.495\,K$.

The bound $m(x,y)\le K$ holds for birth-death chains, for all chains with at most 4 states, for chains with 5 states whose jumps form a tree or whose law $\pi$ is uniform, and for walks that jump at a common rate to states chosen with law $\pi$. In all these classes the constant 1 is the best possible.

The bound $m(x,y)\le K$ also holds for stars with at most three different jump rates at the leaves, for stars with 5 leaves, for stars with $2\pi_0+\min_i\pi_i\ge1$, where 0 is the centre and $i$ runs over the leaves, and for stars whose mean holding times at the leaves are at most $K/4$.

If $\sigma$ is the largest mean time to stationarity in separation, then $m(x,y)\le\frac12K+\frac32\sigma$.

For every chain $\sqrt{m}$ is the distance between the images of $x$ and $y$ under an explicit map into a Hilbert space.

The bound for all chains, the bounds for 3, 4 and 5 states and for stars with 5 leaves, and the bound for three leaf rates use finite computations in exact or ball arithmetic.
\end{abstract}

\section{Introduction}

Let $Q$ be the generator of a finite irreducible reversible continuous-time Markov chain with the set of states $V$ and the stationary law $\pi$. Let $H_y$ be the first time at which the chain is in $y$. Kemeny's constant
\[K=\sum_{y\in V}\pi_y\E_xH_y\]
is the mean time from a state $x$ to an independent state with law $\pi$. It does not depend on $x$. Let $m(x,y)$ be the mean time until two independent walks with generator $Q$, started from $x$ and $y$, are in the same state. How large can $m(x,y)$ be compared with $K$?

In \cite[Proposition 4.4]{loevseth} it was proved that $m(x,y)\le\frac32K$ for all $x$ and $y$. For two different states of a chain with only two states $m(x,y)=K$, so the best constant is at least 1. No chain with $m(x,y)>K$ is known \cite{loevseth}, and the question is whether $m(x,y)\le K$ is always true.

The following was known before. The mean meeting time is at most the maximal mean hitting time \cite[Proposition 14.5]{af}. It is at most an absolute constant times $K$ \cite[Corollary 14.7]{af}, where a small constant was asked for. For vertex-transitive chains, and more generally whenever $\sum_x\pi_x\E_xH_y$ is the same for all $y$, the bound $m(x,y)\le K$ is known: then $m(x,y)=\frac12\E_xH_y$ \cite[Proposition 14.5 and its proof]{af}, and $\E_xH_y\le2K$ \cite[Lemma 3.15]{af}.

\subsection*{Results}

All theorems are about finite irreducible reversible chains in continuous time, and $n$ is the number of states. We begin with an identity. For $t\ge0$ let
\[p_t(x,z)=\frac{\Pr_x(X_t=z)}{\pi_z},\]
where $X_t$ is the walk. Let $Q_1$ and $Q_2$ be $Q$ acting on the first and on the second variable of a function on $V\times V$, and let
\begin{equation}\label{nu}
\nu_z=\pi_z^2\bigl(1+(Q_1+Q_2)m(z,z)\bigr),\qquad F(x)=\sum_y\pi_ym(x,y),\qquad M=\sum_x\pi_xF(x).
\end{equation}

\begin{theorem}[an identity]\label{thid}
The numbers $\nu_z$ form a probability law on $V$, and for all $x$ and $y$
\[m(x,y)=\frac12\sum_z\nu_z\int_0^\infty\bigl(p_t(x,z)-p_t(y,z)\bigr)^2dt .\]
Moreover
\[m(x,y)\le F(x)+F(y)-M+\sqrt{(2F(x)-M)(2F(y)-M)},\]
with equality if there are only two states and $x\ne y$.
\end{theorem}

So $\sqrt{m(x,y)}$ is the distance between the images of $x$ and $y$ in a Hilbert space.

\begin{theorem}[birth-death chains]\label{thbd}
If the states can be numbered $0,1,\dots,N$ so that jumps only occur between neighbours, then $m(x,y)\le K$ for all $x$ and $y$, for any rates.
\end{theorem}

\begin{theorem}[a common jump rate]\label{thjump}
If each walk jumps at the same rate to a state chosen with law $\pi$, for any $\pi$, then $m(x,y)\le K$ for all $x$ and $y$.
\end{theorem}

In a \emph{star} the states are a centre $0$ and leaves $1,\dots,N$, and jumps only occur between the centre and a leaf. The mean time that a walk stays at the leaf $i$ before it jumps is $\tau_i=1/Q(i,0)$.

\begin{theorem}[stars]\label{thstar}
We have $m(x,y)\le K$ for all states $x$ and $y$ of a star in each of the following cases.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $2\pi_0+\min_{i\ge1}\pi_i\ge1$, in particular if $\pi_0\ge\frac12$. The leaves may have any masses and any rates.
\item All leaves have the same rate $Q(i,0)$. The centre and the leaves may have any masses.
\item No $\tau_i$ is larger than $K/4$. The centre and the leaves may have any masses.
\end{enumerate}
\end{theorem}

Case (a) contains the walk with unit jump rates on every star with edge weights, since $\pi_0=\frac12$ there. Case (c) contains every star in which $\max\tau_i\le b\min\tau_i$ and $N\ge4b+1$ for some number $b$, because $K\ge(N-1)\min\tau_i$ by \eqref{Kstar} below.

\begin{theorem}[few states]\label{thsmall}
We have $m(x,y)\le K$ for all states $x$ and $y$ of the chain in each of the following cases.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The chain has at most $4$ states.
\item The chain has $5$ states and its stationary law is uniform.
\item The chain has $5$ states, and the pairs of states between which it jumps form a tree.
\item The chain is a star with $5$ leaves.
\end{enumerate}
There is no condition on the rates, and in \textup{(a)}, \textup{(c)} and \textup{(d)} none on the stationary law.
\end{theorem}

\begin{theorem}[three leaf rates]\label{thrates}
If the numbers $Q(i,0)$ of a star take at most three different values, then $m(x,y)\le K$ for all $x$ and $y$. The masses of the centre and of the leaves and the number of leaves may be arbitrary.
\end{theorem}

\begin{theorem}[all chains]\label{thall}
For every finite irreducible reversible chain
\[m(x,y)\le\Bigl(\frac32-\frac1{200}\Bigr)K=1.495\,K\qquad\text{for all $x$ and $y$.}\]
\end{theorem}

So $\frac32$ is not the best constant. The last theorem uses the \emph{separation} between $\pi$ and the law of the walk at time $t$,
\[\sep_x(t)=1-\min_zp_t(x,z),\qquad\sigma_x=\int_0^\infty\sep_x(t)\,dt,\qquad\sigma=\max_x\sigma_x .\]
Here $\sigma_x$ is the mean time to stationarity in separation.

\begin{theorem}[fast mixing]\label{thsep}
For two states $x$ and $y$ let $I=\int_0^\infty\sep_x(t)\,\sep_y(t)\,dt$. For every finite irreducible reversible chain
\begin{enumerate}[label=\textup{(\alph*)}]
\item $m(x,y)\le I+\max_zF(z)$,
\item $F(x)\le M+\sigma_x$ and $m(x,y)\le M+\sigma_x+\sigma_y-I$,
\item $m(x,y)\le\frac12K+\frac32\sigma$.
\end{enumerate}
\end{theorem}

The bound (c) is smaller than $1.495\,K$ exactly if $\sigma<0.995\cdot\frac23K$, for example if $\sigma\le0.663\,K$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lcl@{}}
\toprule
best constant in $m(x,y)\le\text{const}\cdot K$ & previous best bound & here\\
\midrule
birth-death chains & $3/2$ & 1 (sharp)\\
jumps to random states at a common rate & $3/2$ & 1 (sharp)\\
stars, cases (a) and (b) of Theorem \ref{thstar} & $3/2$ & 1 (sharp)\\
stars, case (c) of Theorem \ref{thstar} & $3/2$ & 1\\
3 or 4 states & $3/2$ & 1 (sharp)\\
5 states, uniform $\pi$ or jumps along a tree & $3/2$ & 1 (sharp)\\
stars with 5 leaves & $3/2$ & 1 (sharp)\\
stars with at most three different leaf rates & $3/2$ & 1 (sharp)\\
all chains & $3/2$ & $3/2-1/200$\\
all chains with $\sigma<\frac23K$ & $3/2$ & $1/2+\frac32\sigma/K$\\
\bottomrule
\end{tabular}
\caption{Results. The previous best bounds are from \cite[Proposition 4.4]{loevseth}. For vertex-transitive chains, and so for jumps at a common rate with uniform $\pi$, the constant 1 was known \cite{af}.}
\label{tab}
\end{table}

\paragraph{Computer-assisted steps.} Theorems \ref{thid}, \ref{thbd}, \ref{thjump}, \ref{thstar} and \ref{thsep} are proved without a computer. The proof of Theorem \ref{thsmall} uses exact computer algebra. Theorem \ref{thrates} is reduced to 28 inequalities between polynomials, which a program proves in integer arithmetic. In the proof of Theorem \ref{thall} one statement about two real parameters is proved by a program in ball arithmetic. Section \ref{comp} lists the programs.

\paragraph{Sharpness.} For $x\ne y$ there is equality $m(x,y)=K$ in every chain with two states. This is a birth-death chain, a chain with a common jump rate and a star with one leaf, and it belongs to the cases (a) and (b) of Theorem \ref{thstar}. For the classes of Theorem \ref{thsmall} the constant 1 is treated in Section \ref{small}, and for the class of Theorem \ref{thrates} in Section \ref{rates}. In case (c) of Theorem \ref{thstar} the constant 1 is not claimed to be the best one.

\section{General facts and the identity}\label{general}

\subsection{Notation}

The letters $x,y,z,u,v$ denote states, and $t$ is time. If there is only one state, all claims are trivial, so let $n\ge2$. For functions $a,b$ on $V$ and $f,f'$ on $V\times V$ let
\[\pi(a)=\sum_z\pi_za(z),\qquad\nu(a)=\sum_z\nu_za(z),\qquad\langle f,f'\rangle=\sum_{u,v}\pi_u\pi_vf(u,v)f'(u,v),\]
and let $(a\otimes b)(u,v)=a(u)b(v)$. Let
\begin{align*}
\D(a,b)&=-\sum_x\pi_xa(x)\,Qb(x)=\frac12\sum_{x,y}\pi_xQ(x,y)(a(x)-a(y))(b(x)-b(y)),\\
\DD(f,f')&=-\langle f,(Q_1+Q_2)f'\rangle .
\end{align*}
We write $a\wedge b$ for the minimum and $a^+=\max(a,0)$. By reversibility $p_t$ is symmetric, and $\frac d{dt}p_t(x,\cdot)=Qp_t(x,\cdot)$. We have $m(x,x)=0$, and $(Q_1+Q_2)m=-1$ at all pairs of different states. By the definition of $\nu$ therefore
\begin{equation}\label{Qm}
(Q_1+Q_2)m(u,v)=-1+\ind{u=v}\,\nu_u/\pi_u^2 .
\end{equation}
Here $\nu_u\ge0$, because $m\ge0$ and $m(u,u)=0$. So the right side is at least $-1$.

\subsection{Kemeny's constant}

Let $0<\lambda_1\le\dots\le\lambda_{n-1}$ be the nonzero eigenvalues of $-Q$, with multiplicity, and let
\[G(x,y)=\int_0^\infty(p_t(x,y)-1)\,dt .\]
Then $Q_1G(x,y)=Q_2G(x,y)=1-\ind{x=y}/\pi_x$ and $\sum_y\pi_yG(x,y)=0$. We have $\E_xH_y=G(y,y)-G(x,y)$, because the right side is 0 for $x=y$ and $Q_1$ maps it to $-1$ for $x\ne y$. Hence
\begin{equation}\label{K}
K=\sum_y\pi_yG(y,y)=\int_0^\infty\sum_{j=1}^{n-1}e^{-\lambda_jt}\,dt=\sum_{j=1}^{n-1}\frac1{\lambda_j}.
\end{equation}
In particular $K$ does not depend on $x$. Taking the mean over $x$ gives also
\begin{equation}\label{commute}
K=\frac12\sum_{x,y}\pi_x\pi_y(\E_xH_y+\E_yH_x).
\end{equation}

\subsection{Proof of Theorem \ref{thid}}

The mean of the left side of \eqref{Qm} under $\pi\times\pi$ is 0, so $\sum_z\nu_z=1$. For fixed $z$
\[(Q_1+Q_2)\int_0^\infty(p_t(x,z)p_t(y,z)-1)\,dt=\int_0^\infty\frac d{dt}\bigl(p_t(x,z)p_t(y,z)\bigr)dt=1-\ind{x=y=z}/\pi_z^2 .\]
So $Q_1+Q_2$ maps the function $m(x,y)+\sum_z\nu_z\int_0^\infty(p_t(x,z)p_t(y,z)-1)\,dt$ to 0. This function is therefore constant, and its mean under $\pi\times\pi$ is $M$. Hence
\begin{equation}\label{mrep}
m(x,y)=M-\sum_z\nu_z\int_0^\infty(p_t(x,z)p_t(y,z)-1)\,dt .
\end{equation}
Let $\hat p_x(z,t)=p_t(x,z)-1$. This is a function in the Hilbert space $L^2(\nu\times dt)$, whose scalar product and norm we denote by $\langle\cdot,\cdot\rangle_\nu$ and $\|\cdot\|_\nu$. Taking the mean of \eqref{mrep} over $y$ gives
\begin{equation}\label{Frep}
F(x)=M-\sum_z\nu_zG(x,z).
\end{equation}
For real numbers $a,b$ we have $ab-1=(a-1)+(b-1)+(a-1)(b-1)$, so \eqref{mrep} becomes
\[m(x,y)=F(x)+F(y)-M-\langle\hat p_x,\hat p_y\rangle_\nu .\]
For $y=x$ the left side is 0, so
\begin{equation}\label{norm}
\|\hat p_x\|_\nu^2=2F(x)-M .
\end{equation}
Hence $m(x,y)=\frac12\|\hat p_x\|_\nu^2+\frac12\|\hat p_y\|_\nu^2-\langle\hat p_x,\hat p_y\rangle_\nu=\frac12\|\hat p_x-\hat p_y\|_\nu^2$, which is the identity. The Cauchy-Schwarz inequality gives the bound. If $x$ and $y$ are the only states, then $\pi_x\hat p_x+\pi_y\hat p_y=0$, so $\hat p_x=-(\pi_y/\pi_x)\hat p_y$, and there is equality.\qed

\subsection{The mean of the meeting time}

Let $\mw=m+\frac12G$. By \eqref{Qm} and the formula for $Q_1G$ and $Q_2G$ we have $-(Q_1+Q_2)\mw(x,y)=\ind{x=y}(\pi_x-\nu_x)/\pi_x^2$. Hence
\begin{equation}\label{diagform}
\DD(f,\mw)=\sum_z(\pi_z-\nu_z)f(z,z)\qquad\text{for every function $f$ on $V\times V$.}
\end{equation}
By \eqref{mrep} for $y=x$ we have $0=M-\sum_z\nu_z\int_0^\infty(p_t(x,z)^2-1)\,dt$. We take the mean over $x$ with law $\pi$, use $\sum_x\pi_xp_t(x,z)^2=p_{2t}(z,z)$, and get $\sum_z\nu_zG(z,z)=2M$. Since $m(z,z)=0$, the equations \eqref{diagform} and \eqref{K} now give
\begin{equation}\label{energy}
\DD(\mw,\mw)=\frac12\sum_z(\pi_z-\nu_z)G(z,z)=\frac12(K-2M).
\end{equation}
The left side is nonnegative, so
\begin{equation}\label{Mhalf}
M\le\tfrac12K .
\end{equation}
This is \cite[Proposition 4.1]{loevseth}. The equations \eqref{Qm}, \eqref{Frep}, \eqref{diagform} and \eqref{energy} are also in the proofs of Propositions 4.1 and 4.3 there. The Cauchy-Schwarz inequality for $\DD$ gives
\begin{equation}\label{CS}
\Bigl|\sum_z(\pi_z-\nu_z)f(z,z)\Bigr|\le\sqrt{\tfrac12(K-2M)}\;\DD(f,f)^{1/2}\qquad\text{for every $f$.}
\end{equation}

\section{Birth-death chains}\label{bd}

In this section we prove Theorem \ref{thbd}. The states are $0,1,\dots,N$, and $Q(u,v)>0$ exactly if $|u-v|=1$.

\paragraph{Reduction to the ends.} Let $x'\le x\le y\le y'$. Let $X_t$ and $X'_t$ start from $x$ and $x'$ and move independently until they meet, then together. Let $Y_t$ and $Y'_t$ start from $y$ and $y'$ and do the same, independently of the first pair. Two walks that jump only between neighbours, and never at the same time, cannot exchange their order without meeting. So $X'_t\le X_t$ and $Y_t\le Y'_t$ at all times. When $X'$ and $Y'$ meet for the first time, $X_t\ge X'_t=Y'_t\ge Y_t$, so $X$ and $Y$ have met by then. Hence $m(x,y)\le m(0,N)$.

\paragraph{The law of the meeting time.} Let now $X_t$ and $Y_t$ be independent walks from $0$ and from $N$, let $T$ be the time at which they meet, and let $\mu^0=\mu^0(t)$ and $\mu^N=\mu^N(t)$ be their laws at time $t$. Exchanging the walks after $T$ shows that $\Pr(X_t<Y_t,\,T\le t)=\Pr(X_t>Y_t,\,T\le t)$, and the last probability is $\Pr(X_t>Y_t)$, since the walks start in the other order. So
\[\Pr(T>t)=\Pr(X_t<Y_t)-\Pr(X_t>Y_t)=[\mu^0,\mu^N],\qquad\text{where }[a,b]=\sum_{u<v}(a_ub_v-b_ua_v).\]
Let $\Delta=\mu^0-\mu^N$ and $\gamma=\varpi\mu^0+(1-\varpi)\mu^N$ with $0\le\varpi\le1$. As $[\cdot,\cdot]$ is bilinear and antisymmetric, $[\Delta,\gamma]=[\mu^0,\mu^N]$ for every $\varpi$. For a vector $a$ write $\bar a_u=\sum_{v<u}a_v+\frac12a_u$. Since $\gamma$ has the sum 1, we have $[\Delta,\gamma]=\sum_u\Delta_u(1-2\bar\gamma_u)$.

\begin{lemma}\label{claimbd}
For every $t$ we have $\Pr(T>t)\le\Theta(t):=\sum_u\Delta_u(1-2\bar\pi_u)$.
\end{lemma}
\begin{proof}
Let $\zeta=\gamma-\pi$. Both $\Delta$ and $\zeta$ have the sum 0, so summation by parts gives
\[\Theta(t)-\Pr(T>t)=2\sum_u\Delta_u\bar\zeta_u=-2\sum_u\zeta_u\bar\Delta_u .\]
So it suffices to find $\varpi$ and a number $b$ with $(\bar\Delta_u-b)\,\zeta_u\le0$ for all $u$.

(i) \emph{The shape of $\bar\Delta$.} The matrix with the entries $p_t(u,v)$ is totally positive \cite{karlin}. In particular $p_t(0,u)p_t(z,v)\ge p_t(0,v)p_t(z,u)$ for $u<v$ and all $z$. We multiply by $\pi_z$, add over $z$ and get $p_t(0,u)\ge p_t(0,v)$. So $p_t(0,\cdot)$ does not increase, and in the same way $p_t(N,\cdot)$ does not decrease. Hence $\Delta_u=\pi_u(p_t(0,u)-p_t(N,u))$ is first $\ge0$ and then $\le0$. The same holds for the differences $\bar\Delta_{u+1}-\bar\Delta_u=\frac12(\Delta_u+\Delta_{u+1})$. So $\bar\Delta$ does not decrease before a strict ascent, and it does not increase after a strict descent.

(ii) \emph{The signs of $\zeta$.} We have $\zeta_u/\pi_u=\sum_vp_t(u,v)\bigl(\varpi\ind{v=0}+(1-\varpi)\ind{v=N}-\pi_v\bigr)$. The vector in brackets has at most two sign changes, and if it has two, their order is $+,-,+$. By the variation diminishing property of totally positive matrices \cite{karlin}, including its statement on the order of the signs, the signs of $\zeta$ are $+,-,+$, where blocks may be missing.

(iii) \emph{The choice of $\varpi$.} Call $\varpi$ \emph{left-bad} if there are $i<k$ with $\zeta_i>0>\zeta_k$ and $\bar\Delta_i>\bar\Delta_k$. Call it \emph{right-bad} if there are $j<l$ with $\zeta_j<0<\zeta_l$ and $\bar\Delta_l>\bar\Delta_j$. If $\varpi$ is neither, then $\bar\Delta$ is at each state with $\zeta>0$ at most as large as at each state with $\zeta<0$, so a suitable $b$ exists.

The two sets of bad values are open in $[0,1]$, because $\zeta$ depends continuously on $\varpi$ and $\bar\Delta$ does not depend on it. They are disjoint. Indeed, if $\varpi$ is in both, then $i<k$, $i<j$, $k<l$ and $j<l$ by (ii). By (i) the function $\bar\Delta$ does not increase from $k$ on, because $\bar\Delta_i>\bar\Delta_k$, and it does not decrease up to $j$, because $\bar\Delta_l>\bar\Delta_j$. If $k\le j$, then $\bar\Delta_i\le\bar\Delta_j\le\bar\Delta_k$, a contradiction to $\bar\Delta_i>\bar\Delta_k$. If $j<k$, then $\bar\Delta_k\ge\bar\Delta_l>\bar\Delta_j\ge\bar\Delta_i>\bar\Delta_k$, again a contradiction.

For $\varpi=1$ the function $\zeta/\pi=p_t(0,\cdot)-1$ does not increase, so $\varpi=1$ is not right-bad. For $\varpi=0$ it does not decrease, so $\varpi=0$ is not left-bad. So neither set is all of $[0,1]$. As $[0,1]$ is connected, it is not the union of two disjoint nonempty open sets. So some $\varpi$ is neither left-bad nor right-bad.
\end{proof}

\paragraph{The time integral.} For the edge $e$ between $u$ and $u+1$ let $r_e=1/(\pi_uQ(u,u+1))$ be its resistance, and let $\Pi_e=\pi_0+\dots+\pi_u$. Let $a(v)=\sum r_e\Pi_e(1-\Pi_e)$, where the sum is over the edges $e$ left of $v$. If $e$ and $e'$ are the edges on the left and on the right of $v$, then
\[\pi_vQa(v)=\Pi_{e'}(1-\Pi_{e'})-\Pi_e(1-\Pi_e)=\pi_v(1-2\bar\pi_v),\]
where the terms of missing edges are 0. So
\[\Theta(t)=\sum_u(\mu^0-\mu^N)_u\,Qa(u)=\frac d{dt}\bigl(\E_0a(X_t)-\E_Na(X_t)\bigr).\]
For $t\to\infty$ the difference tends to 0. Hence $\int_0^\infty\Theta(t)\,dt=a(N)-a(0)=\sum_er_e\Pi_e(1-\Pi_e)$. On a path the mean commute time $\E_xH_y+\E_yH_x$ is the sum of $r_e$ over the edges between $x$ and $y$. So by \eqref{commute} the last sum is $K$. Therefore
\[m(0,N)=\int_0^\infty\Pr(T>t)\,dt\le\int_0^\infty\Theta(t)\,dt=K .\qed\]

\section{A common jump rate}\label{jump}

In this section we prove Theorem \ref{thjump}. We may take the rate to be 1, where a walk may also choose its present state. Then $\E_xH_y=1/\pi_y$ for $x\ne y$, so $K=\sum_{y\ne x}1=n-1$.

Let $x\ne y$. The first of the two walks to choose a new state does so after a mean time of $\frac12$, and it is each of the two with probability $\frac12$. So
\begin{equation}\label{jump1}
m(x,y)=\tfrac12\bigl(1+F(x)+F(y)\bigr)\qquad\text{for }x\ne y .
\end{equation}
We take the mean over $y$ with law $\pi$, where $m(x,x)=0$, and get $F(x)(1+2\pi_x)=1-\pi_x+M$. Let
\[h_x=\frac1{1+2\pi_x},\qquad H=\sum_xh_x .\]
Then $F(x)+\frac12=(M+\frac32)h_x$. Since $\pi_xh_x=\frac12(1-h_x)$, the mean over $x$ is $M+\frac12=(M+\frac32)\cdot\frac12(n-H)$, that is, $(M+\frac32)(H+2-n)=2$. So $H+2-n>0$, and \eqref{jump1} becomes
\begin{equation}\label{jump2}
m(x,y)=\frac{h_x+h_y}{H+2-n}\qquad\text{for }x\ne y .
\end{equation}

For $n=2$ this is $1=K$.

Let $n=3$, and let $z$ be the third state. The claim $m(x,y)\le2$ is $h_x+h_y+2h_z\ge2$. The function $1/(1+2b)$ is convex in $b\ge0$, so $h_x+h_y\ge2/(1+\pi_x+\pi_y)=2/(2-\pi_z)$. Hence it is enough that $1/(2-\pi_z)+1/(1+2\pi_z)\ge1$, that is, $3+\pi_z\ge(2-\pi_z)(1+2\pi_z)$. This holds, because the difference of the two sides is $1-2\pi_z+2\pi_z^2>0$.

Let $n\ge4$. By the same convexity $H\ge n/(1+2/n)=n^2/(n+2)$, so $H+2-n\ge4/(n+2)$. As $h_x+h_y\le2$, we get $m(x,y)\le(n+2)/2\le n-1=K$.\qed

\section{Stars}\label{stars}

In this section we prove Theorem \ref{thstar}. The states are the centre $0$ and the leaves $1,\dots,N$, so $n=N+1$, and $i,j,k$ are leaves. Let
\[m_i=m(0,i),\qquad K_i=(1-\pi_i)\tau_i .\]

\subsection{The equations}

The mean time for a round trip between $0$ and $i$ is $\tau_i/\pi_i$, and round-trip times are additive along the edges. In \eqref{commute} the edge to $i$ lies between $x$ and $y$ with probability $2\pi_i(1-\pi_i)$, so
\begin{equation}\label{Kstar}
K=\sum_iK_i=\sum_i(1-\pi_i)\tau_i .
\end{equation}
From two leaves $i\ne j$ the first jump goes to the centre, so
\begin{equation}\label{s1}
m(i,j)=\frac{\tau_i\tau_j+\tau_im_i+\tau_jm_j}{\tau_i+\tau_j}.
\end{equation}
The centre jumps to $j$ at rate $\pi_j/(\pi_0\tau_j)$. With $m(i,i)=0$ this gives
\begin{equation}\label{s2}
\frac{m_i}{\tau_i}+\sum_j\frac{\pi_j}{\pi_0\tau_j}\bigl(m_i-m(i,j)\bigr)=1 .
\end{equation}
For $j\ne i$ we have by \eqref{s1}
\begin{equation}\label{s1b}
\frac{m_i-m(i,j)}{\tau_j}=\frac{m_i-m_j-\tau_i}{\tau_i+\tau_j}.
\end{equation}
Put $\tau_0=0$ and $m_0=0$, and for a leaf $i$ and a state $l$, which may be the centre, let
\[a_{il}=\frac{\tau_i}{\tau_i+\tau_l},\qquad\text{so }a_{i0}=1\text{ and }a_{ii}=\tfrac12 .\]
Then \eqref{s2}, multiplied by $\pi_0\tau_i$, is
\begin{equation}\label{s5}
\pi_im_i+\sum_{l\ne i}\pi_la_{il}(m_i-m_l-\tau_i)=0,\qquad\text{where $l=0$ is included.}
\end{equation}

\subsection{Proof of case (a)}

Let $b_{ij}=1-\pi_i-\pi_j\ge0$ and $m_i=K_i+D_i$. We multiply \eqref{s2} by $\pi_0$, insert \eqref{s1b} and use $\pi_0=1-\pi_i-\sum_{j\ne i}\pi_j$ and
\[\pi_i\tau_i+(1-\pi_j)\tau_j-\pi_i(\tau_i+\tau_j)=b_{ij}\tau_j .\]
The result is
\begin{equation}\label{AD}
(AD)_i:=\frac{(\pi_0+\pi_i)D_i}{\tau_i}+\sum_{j\ne i}\frac{\pi_j(D_i-D_j)}{\tau_i+\tau_j}=\sum_{j\ne i}\pi_jb_{ij}a_{ji}.
\end{equation}
Let $\tau_{ik}=\tau_i\tau_k/(\tau_i+\tau_k)$ and $E_i=\sum_{k\ne i}b_{ik}\tau_{ik}$.

\emph{Step 1. If $D_i\le E_i$ for all $i$, then $m\le K$.} We have $b_{ik}\tau_{ik}\le(1-\pi_k)\tau_k=K_k$. So $m_i=K_i+D_i\le K_i+\sum_{k\ne i}K_k=K$. For leaves $i\ne j$ equation \eqref{s1} gives
\[(\tau_i+\tau_j)(K-m(i,j))=\tau_i\tau_jb_{ij}+(\tau_i+\tau_j)\sum_{k\ne i,j}K_k-\tau_iD_i-\tau_jD_j .\]
In $\tau_iE_i+\tau_jE_j$ the two terms with the pair $\{i,j\}$ add up to $(\tau_i+\tau_j)b_{ij}\tau_{ij}=\tau_i\tau_jb_{ij}$, and the other terms are at most $(\tau_i+\tau_j)\sum_{k\ne i,j}K_k$. So $m(i,j)\le K$.

\emph{Step 2. We have $D_i\le E_i$ for all $i$.} The matrix $A$ in \eqref{AD} is strictly diagonally dominant with a positive diagonal and nonpositive entries off the diagonal. So $A^{-1}$ has nonnegative entries, and it is enough that $AE\ge AD$ in every row. Fix $i$. Then $E_i/\tau_i=\sum_{k\ne i}b_{ik}a_{ki}$, and the right side of \eqref{AD} is $\sum_{k\ne i}\pi_kb_{ik}a_{ki}$. For $j\ne i$
\[E_i-E_j=\sum_{k\ne i,j}\bigl[b_{ik}(\tau_{ik}-\tau_{jk})-(\pi_i-\pi_j)\tau_{jk}\bigr].\]
Here
\[\frac{\tau_{ik}-\tau_{jk}}{\tau_i+\tau_j}=\frac{\tau_k^2(\tau_i-\tau_j)}{(\tau_i+\tau_k)(\tau_j+\tau_k)(\tau_i+\tau_j)}\ge-a_{ki}\qquad\text{and}\qquad\frac{\tau_{jk}}{\tau_i+\tau_j}\le a_{ki},\]
the latter because $(\tau_j+\tau_k)(\tau_i+\tau_j)-\tau_j(\tau_i+\tau_k)=\tau_j^2+\tau_i\tau_k\ge0$. So $(E_i-E_j)/(\tau_i+\tau_j)\ge-\sum_{k\ne i,j}(b_{ik}+\pi_i)a_{ki}$. For fixed $k$ the sum of $\pi_j$ over the leaves $j\ne i,k$ is $b_{ik}-\pi_0$. Therefore $(AE-AD)_i$ is at least the sum over $k\ne i$ of $a_{ki}$ times
\[b_{ik}(\pi_0+\pi_i)-(b_{ik}-\pi_0)(b_{ik}+\pi_i)-\pi_kb_{ik}=b_{ik}(2\pi_0-1+\pi_i)+\pi_0\pi_i ,\]
where we used $\pi_k=1-\pi_i-b_{ik}$. By the assumption in (a) this is nonnegative.\qed

\subsection{Proof of case (b)}

We scale time so that $\tau_i=1$ for all leaves. For $N\le2$ the star is a birth-death chain, and Theorem \ref{thbd} applies. Let $N\ge3$. Now $K=\sum_i(1-\pi_i)=N-1+\pi_0$.

\emph{The solution.} By \eqref{s1} we have $m(i,j)=\frac12(1+m_i+m_j)$ for $i\ne j$, and \eqref{s2} becomes
\[(1+\pi_0+2\pi_i)\,m_i=1+\pi_0-\pi_i+F(0),\qquad F(0)=\sum_j\pi_jm_j .\]
Extending the notation of Section \ref{jump}, where the centre has the mass 0, we put
\[h_i=\frac{1+\pi_0}{1+\pi_0+2\pi_i},\qquad H=\sum_ih_i,\qquad\bar C=\frac32+\frac{F(0)}{1+\pi_0}.\]
Then $m_i+\frac12=\bar Ch_i$. We multiply by $\pi_i$ and add over the leaves. Since $\pi_ih_i=\frac12(1+\pi_0)(1-h_i)$, this gives $F(0)+\frac12(1-\pi_0)=\frac12\bar C(1+\pi_0)(N-H)$. On the left we insert $F(0)=(1+\pi_0)(\bar C-\frac32)$ and get
\begin{equation}\label{s4}
m_i=\bar Ch_i-\tfrac12,\qquad m(i,j)=\tfrac12\bar C(h_i+h_j),\qquad\bar C=\frac{2(1+2\pi_0)}{(1+\pi_0)(H+2-N)}.
\end{equation}

\emph{The case $N\ge4$.} As $h_i\le1$, all mean meeting times are at most $\bar C$. By convexity $H\ge N^2(1+\pi_0)/(N(1+\pi_0)+2(1-\pi_0))$, so
\[H+2-N\ge\frac{4(1+(N-1)\pi_0)}{N+2+(N-2)\pi_0}.\]
So $\bar C\le K$ follows from
\[2(N-1+\pi_0)(1+\pi_0)(1+(N-1)\pi_0)\ge(1+2\pi_0)(N+2+(N-2)\pi_0).\]
The left side is $2(N-1)+2(N^2-N+1)\pi_0+2(N^2-N+1)\pi_0^2+2(N-1)\pi_0^3$, and the right side is $N+2+(3N+2)\pi_0+(2N-4)\pi_0^2$. For $N\ge4$ each coefficient on the left is at least the one on the right.

\emph{The case $N=3$, two leaves.} Let the leaves of the pair be $1$ and $2$. By \eqref{s4} the claim $m(1,2)\le2+\pi_0$ is $(1+2\pi_0)(h_1+h_2)\le(1+\pi_0)(2+\pi_0)(H-1)$, that is,
\[(1+\pi_0+\pi_0^2)(h_1+h_2)\ge(1+\pi_0)(2+\pi_0)(1-h_3).\]
By convexity $h_1+h_2\ge2(1+\pi_0)/(1+\pi_0+\pi_1+\pi_2)=2(1+\pi_0)/(2-\pi_3)$, and $1-h_3=2\pi_3/(1+\pi_0+2\pi_3)$. So it is enough that $(1+\pi_0+\pi_0^2)(1+\pi_0+2\pi_3)\ge(2+\pi_0)\pi_3(2-\pi_3)$. The difference of the two sides is
\[(1+\pi_0)(1+\pi_0+\pi_0^2)-2(1-\pi_0^2)\pi_3+(2+\pi_0)\pi_3^2\ge1-2\pi_3+2\pi_3^2>0 .\]

\emph{The case $N=3$, centre and leaf.} Let the leaf be $1$. By convexity
\[h_2+h_3-1\ge\frac{2(1+\pi_0)}{2-\pi_1}-1=\frac{2\pi_0+\pi_1}{2-\pi_1}\ge0 .\]
By \eqref{s4} the claim $m_1\le2+\pi_0$ is $2(1+2\pi_0)h_1\le(\frac52+\pi_0)(1+\pi_0)(h_1+h_2+h_3-1)$. It holds because $(\frac52+\pi_0)(1+\pi_0)-2(1+2\pi_0)=\frac12-\frac12\pi_0+\pi_0^2>0$.\qed

\subsection{Proof of case (c)}

We scale time so that $\max_i\tau_i=1$, so $K\ge4$. In this section all sums over $l$ include the centre $l=0$. Let
\[\bar\tau=\sum_l\pi_l\tau_l,\qquad\hat\tau=\sum_l\pi_l^2\tau_l,\qquad\Upsilon=\bigl(1-\tfrac12\bar\tau\bigr)^2,\qquad d_l=m_l-F(0),\qquad W_i=\sum_l\pi_la_{il}.\]
Let $\pi_*$ be the largest mass of a leaf and $m_*$ the largest mean meeting time. As $0\le\bar\tau\le1$, we have $\Upsilon=1-\bar\tau+\frac14\bar\tau^2\le1-\frac34\bar\tau\le1$. Note that $F(0)=\sum_l\pi_lm_l$, so $\sum_l\pi_ld_l=0$.

\emph{Step 1. We have $2F(0)\le K+\hat\tau$.} Let $m'_i=m_i-\frac12\tau_i$ for the leaves $i$. We divide \eqref{s5} by $\tau_i$ and get
\[\frac{(\pi_0+\pi_i)m'_i}{\tau_i}+\sum_{j\ne i}\frac{\pi_j(m'_i-m'_j)}{\tau_i+\tau_j}=\frac12-\pi_i ,\]
where $j$ runs over leaves. We multiply by $\pi_im'_i$ and add over $i$. The double sum becomes $\frac12\sum_{i,j}\pi_i\pi_j(m'_i-m'_j)^2/(\tau_i+\tau_j)\ge0$. So
\[\sum_i\frac{(\pi_im'_i)^2}{\tau_i}\le\sum_i\bigl(\tfrac12-\pi_i\bigr)\pi_im'_i .\]
Since $(\pi_im'_i)^2/\tau_i\ge(1-\pi_i)\pi_im'_i-\frac14(1-\pi_i)^2\tau_i$, it follows that $\sum_i\pi_im'_i\le\frac12\sum_i(1-\pi_i)^2\tau_i$. Hence $F(0)=\sum_i\pi_im'_i+\frac12\bar\tau\le\frac12\sum_i(1-\pi_i+\pi_i^2)\tau_i=\frac12(K+\hat\tau)$.

\emph{Step 2. We have $d_l\le1-\bar\tau+\tau_l$ for all $l$.} Fix a leaf $i$. We add $\frac12\pi_im_i$ to both sides of \eqref{s5} and collect the terms with $m_i$. This gives
\[m_i(W_i+\pi_i)=\tau_i\bigl(W_i-\tfrac12\pi_i\bigr)+\sum_l\pi_la_{il}m_l .\]
So $m_i\le\tau_i+\sum_l\pi_la_{il}m_l/W_i$. As $\sum_l\pi_ld_l=0$,
\begin{equation}\label{s6}
d_i\le\tau_i+\frac1{W_i}\sum_l\pi_l\Bigl(a_{il}-\frac{\tau_i}{1+\tau_i}\Bigr)d_l,\qquad\text{where }a_{il}-\frac{\tau_i}{1+\tau_i}=\frac{a_{il}(1-\tau_l)}{1+\tau_i}\ge0 .
\end{equation}
Let $d_*$ be the maximum of $d_l-\tau_l$ over the leaves, attained at $i$. If $d_*<0$, the claim is clear for the leaves. If $d_*\ge0$, then $d_l\le d_*+\tau_l$ also for $l=0$, since $d_0=-F(0)\le0$. By \eqref{s6}
\[d_*W_i\le d_*\Bigl(W_i-\frac{\tau_i}{1+\tau_i}\Bigr)+\sum_l\pi_l\Bigl(a_{il}-\frac{\tau_i}{1+\tau_i}\Bigr)\tau_l ,\]
and the bracket in the last sum, multiplied by $\tau_l$, is $\frac{\tau_i}{1+\tau_i}(1-\tau_l)\frac{\tau_l}{\tau_i+\tau_l}\le\frac{\tau_i}{1+\tau_i}(1-\tau_l)$. So $d_*\le\sum_l\pi_l(1-\tau_l)=1-\bar\tau$. For $l=0$ the claim is clear, since $d_0\le0$.

\emph{Step 3. We have $m_*\le F(0)+\frac12(3+\Upsilon)$.} By Step 2 we have $(1-\tau_l)d_l\le(1-\tau_l)(1-\bar\tau+\tau_l)\le\Upsilon$. So \eqref{s6} gives $d_i\le\tau_i+\Upsilon/(1+\tau_i)$ for each leaf $i$. The right side is convex in $\tau_i\in[0,1]$, so it is at most $\max(\Upsilon,1+\frac12\Upsilon)\le\frac12(3+\Upsilon)$. This settles the pairs $(0,i)$. For two leaves $i$ and $j$ equation \eqref{s1} gives $m(i,j)-F(0)=(\tau_i\tau_j+\tau_id_i+\tau_jd_j)/(\tau_i+\tau_j)$. So it is enough that
\[\tau\tau'+\tau^2+\tau'^2+\frac{\Upsilon\tau}{1+\tau}+\frac{\Upsilon\tau'}{1+\tau'}-\frac12(3+\Upsilon)(\tau+\tau')\le0\qquad\text{for }\tau,\tau'\in[0,1].\]
The left side is convex in $\tau$ and in $\tau'$, because $2-2\Upsilon/(1+\tau)^3\ge0$. So its maximum is attained at a corner. The values are 0 at $(0,0)$ and $(1,1)$, and $-\frac12$ at $(1,0)$ and $(0,1)$.

\emph{Step 4. The end.} If $\pi_*\le\frac34$, then $\hat\tau\le\frac34\bar\tau$, and Steps 1 and 3 give
\[m_*\le\tfrac12\bigl(K+\tfrac34\bar\tau\bigr)+\tfrac12\bigl(4-\tfrac34\bar\tau\bigr)=\tfrac12K+2\le K .\]
Let $\pi_*>\frac34$, and let $k$ be the leaf with $\pi_k=\pi_*$. The number $b=\sum_{l\ne k}\pi_la_{kl}$ is at most $1-\pi_*$. As $m_l\le m_*$ and $\tau_k\le1$, equation \eqref{s5} gives $m_k(\pi_*+b)\le b(1+m_*)$. Since $b/(\pi_*+b)$ increases in $b$, it follows that $m_k\le(1-\pi_*)(1+m_*)$. Hence
\[F(0)\le\pi_*m_k+(1-\pi_*)m_*\le\pi_*(1-\pi_*)+(1-\pi_*^2)m_* .\]
With Step 3 and $\Upsilon\le1$ we get $m_*\le2+\pi_*(1-\pi_*)+(1-\pi_*^2)m_*$, that is,
\[m_*\le\frac2{\pi_*^2}+\frac1{\pi_*}-1<\frac{35}9<4\le K .\qed\]

\section{Few states}\label{small}

In this section we prove Theorem \ref{thsmall}. A positive multiple of $K-m(x,y)$ is written as a sum of squares and of terms with positive coefficients.

\subsection{The claim as an inequality between polynomials}

We write the rates as $Q(i,j)=c_{ij}/p_i$ with conductances $c_{ij}=c_{ji}\ge0$ and masses $p_i>0$, whose sum $P$ need not be 1. So $\pi_i=p_i/P$. Let $x\ne y$; for $x=y$ there is nothing to prove.

\emph{Kemeny's constant.} Let $\mathcal L$ be the Laplacian of the conductances, so $\mathcal L_{ij}=-c_{ij}$ for $i\ne j$, and the rows of $\mathcal L$ have the sum 0. Then $-Q=\diag(p)^{-1}\mathcal L$. We compare the coefficients of $\lambda$ and $\lambda^2$ in the polynomial $\det(\lambda\diag(p)-\mathcal L)$. The minor of $\mathcal L$ without row and column $i$ is the same number $\mathcal T$ for every $i$, and $\mathcal T$ is the sum over all spanning trees of the product of the conductances of their edges. For $i<j$ let $\mathcal T_{ij}$ be the minor of $\mathcal L$ without the rows and columns $i$ and $j$. Up to the sign, which alternates, the coefficients of $\lambda$ and $\lambda^2$ are $\sum_i\mathcal Tp_i=\mathcal TP$ and $\mathcal N_K=\sum_{i<j}p_ip_j\mathcal T_{ij}$. By \eqref{K} the number $K$ is the sum of the inverses of the nonzero roots of the polynomial. This is the ratio of the two coefficients, so
\begin{equation}\label{KN}
K=\mathcal N_K/(P\mathcal T).
\end{equation}

\emph{The meeting time.} The numbers $m(i,j)=m(j,i)$ of the unordered pairs $i\ne j$ are the solution of a linear system. We multiply the equation of the pair $\{i,j\}$ by $p_ip_j$:
\begin{equation}\label{pairs}
\sum_{k\ne i}p_jc_{ik}(m(i,j)-m(k,j))+\sum_{k\ne j}p_ic_{jk}(m(i,j)-m(i,k))=p_ip_j ,\qquad m(k,k)=0 .
\end{equation}
The matrix $A$ of this system is symmetric. It is the Laplacian of a graph on the unordered pairs, with additional nonnegative terms on the diagonal for the jumps with which the walks meet. By the matrix-tree theorem $\det A$ is a polynomial in the $c_{ij}$ and $p_i$ with nonnegative coefficients. It is positive if from every pair there is a chain of steps with positive coefficients in \eqref{pairs} that leads to an equal pair. For an irreducible chain this is the case. By Cramer's rule $m(x,y)=\mathcal N_m/\det A$ with a polynomial $\mathcal N_m$.

\emph{The polynomial $R$.} Let $R=\mathcal N_K\det A-\mathcal N_mP\,\mathcal T$. Then
\begin{equation}\label{Rsmall}
K-m(x,y)=\frac R{P\,\mathcal T\det A},
\end{equation}
and $P$, $\mathcal T$ and $\det A$ are positive for every irreducible chain. So $m(x,y)\le K$ holds exactly if $R\ge0$.

\subsection{The certificates}

The programs of Section \ref{comp} compute $R$ exactly, with integer coefficients, from the determinants above. Let $X^{\mathbf a}$ be the monomial with the vector $\mathbf a$ of exponents in the variables $c_{ij}$ and $p_i$. A certificate is a list of terms
\[\upsilon\Bigl(\sum_{\mathbf a}k_{\mathbf a}X^{\mathbf a/2}\Bigr)^2\]
with rational weights $\upsilon>0$ and integers $k_{\mathbf a}$. The vectors $\mathbf a$ in one term agree modulo 2, so each term is a polynomial, and it is nonnegative for nonnegative variables. The program subtracts the terms from $R$, averaged over the relabellings of the states that preserve the graph of possible jumps and the pair $\{x,y\}$, and checks that no negative coefficient is left. Hence $R\ge0$ for all nonnegative values of the variables. Table \ref{tabsmall} shows the cases of Theorem \ref{thsmall}, where (a) stands for exactly 4 states.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lllll@{}}
\toprule
case & pairs $\{x,y\}$ up to relabelling & monomials of $R$ & negative coefficients & squares\\
\midrule
(a) & 1 & 27439 & 1057 & 411\\
(b) & 1 & 322224 & 0 & none needed\\
(c) & 15, for the 3 trees with 5 vertices & at most 9000 each & in 5 of the 15 & 42, 57, 72, 94, 119\\
(d) & 2: centre and leaf, two leaves & 152149 and 140035 & 569 and 1104 & 91 and 297\\
\bottomrule
\end{tabular}
\caption{The polynomials $R$ and their certificates.}
\label{tabsmall}
\end{table}

In (a) and (b) all pairs $\{x,y\}$ are equivalent by relabelling, because the conductances and masses are free or the masses are all equal, and some conductances may be 0, as long as the chain is irreducible. In (c) the program checks that each of the 125 labelled trees with 5 vertices, with the pair $\{x,y\}=\{0,1\}$, is a relabelling of one of the 15 listed cases, and it does the same for (d). This proves the theorem for 4 and more states.

\emph{Chains with 3 states.} Let a chain have the states $0,1,2$, masses $p_0,p_1,p_2$ and conductances $c_{01},c_{02},c_{12}$. In the polynomials for 4 states we put $p_3=0$, $c_{03}=1$ and $c_{13}=c_{23}=0$. We show that then $\mathcal N_K/(P\mathcal T)=K$ and $\mathcal N_m/\det A=m(0,1)$ with the numbers $K$ and $m(0,1)$ of the chain with 3 states, and that $\det A>0$. Clearly $P$ does not change. Every spanning tree must use the edge $\{0,3\}$, so $\mathcal T$ does not change. For $i<j\le2$ the minor $\mathcal T_{ij}$ does not change either: its row and column $3$ hold only the entry $1$ on the diagonal if $0\in\{i,j\}$, and otherwise it is $\det\bigl(\begin{smallmatrix}c_{01}+c_{02}+1&-1\\-1&1\end{smallmatrix}\bigr)=c_{01}+c_{02}$. The terms with $p_3$ vanish, so by \eqref{KN} the number $\mathcal N_K/(P\mathcal T)$ is the constant $K$ of the 3 states. In the system \eqref{pairs} the pair $\{0,3\}$ has the equation $p_0m(0,3)=0$. For $j=1,2$ the pair $\{j,3\}$ has the equation $p_j(m(j,3)-m(j,0))=0$, and the equations of the pairs without 3 are solved by the meeting times of the 3 states, because the additional term $p_j(m(0,j)-m(3,j))$ is 0. From every pair there is a chain of steps to an equal pair: from $\{0,3\}$ directly, from $\{j,3\}$ through $\{0,j\}$, and from the other pairs as in the chain with 3 states. So $\det A>0$ and $\mathcal N_m/\det A=m(0,1)$. Hence $K-m(0,1)=R/(P\,\mathcal T\det A)\ge0$, because $R\ge0$ for all nonnegative variables. The numbering is arbitrary, so this covers all pairs.

For two different states of a chain with 2 states $m(x,y)=K$. This completes the proof of Theorem \ref{thsmall}.\qed

\subsection{The constant 1 cannot be lowered}

For 3 and 4 states, and in each of the classes (b), (c) and (d), there are chains for which $m(x,y)/K$ is as close to 1 as we like. Divide the states into two connected groups, and multiply the conductances between the groups by a small number $\varepsilon>0$. As $\varepsilon\to0$, the chain seen in time units of $1/\varepsilon$ converges to a chain with two states, the two groups. For all small $\varepsilon$ and all starting states the walks meet within one such time unit with a probability that is bounded below. So the tails of the meeting time are uniformly geometric, and the mean times converge. One nonzero eigenvalue of $-Q$ is of order $\varepsilon$ and the others stay bounded below, so $K$ converges in these units too. For two different states of a chain with two states $m=K$. Let $x$ and $y$ be in different groups. Then $m(x,y)/K\to1$.

\section{Stars with at most three leaf rates}\label{rates}

In this section we prove Theorem \ref{thrates}. The notation is that of Section \ref{stars}. For $N=1$ the star is a birth-death chain, and Theorem \ref{thbd} applies. Let $N\ge2$. We show first that $m$ is largest at two leaves, and then that we may take equal masses within each class of leaves with the same rate, up to the two leaves of the pair. This leaves 28 inequalities between polynomials in at most 12 nonnegative variables.

\subsection{The maximal pair consists of two leaves}\label{maxpair}

Suppose that the largest mean meeting time is $m_i$ for a leaf $i$. For a leaf $l\ne i$ the inequality $m(i,l)\le m_i$ says by \eqref{s1} that $\tau_i\tau_l+\tau_lm_l\le\tau_lm_i$, that is, $m_i-m_l-\tau_i\ge0$. Since $N\ge2$ there is such a leaf $l$, so also $m_i-\tau_i\ge m_l\ge0$, which is the bracket for $l=0$ in \eqref{s5}. So all terms of the sum in \eqref{s5} are nonnegative. But $\pi_im_i>0$, a contradiction. Hence the maximum is attained at two different leaves, and it is enough to show that $m(i,j)\le K$ for all leaves $i\ne j$.

\subsection{Equal masses within a class}

In this section the number of different rates is arbitrary. A \emph{class} is the set of all leaves with the same value of $\tau$. The indices $r$ and $r'$ denote classes. Let class $r$ have the holding time $\tau_r$, $N_r$ leaves and the total mass $g_r$. Let $a_{rr'}=\tau_r/(\tau_r+\tau_{r'})$, so $a_{rr}=\frac12$, and
\[W_r=\pi_0+\sum_{r'}a_{rr'}g_{r'},\qquad\Lambda_r=\sum_{i\in r}\frac{\pi_i}{W_r+\pi_i},\qquad C_r=\frac32\tau_rW_r+\sum_{r'}a_{rr'}\sum_{l\in r'}\pi_lm_l .\]
So $W_r$ is the number $W_i$ of Section \ref{stars} for the leaves $i$ of class $r$.

\begin{lemma}\label{equalize}
Fix $\pi_0$, all $\tau_r$, $N_r$ and $g_r$, and a pair of leaves $i\ne j$. Then $K$ is fixed, and $m(i,j)$ does not decrease in each of the following two changes.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The masses of the leaves other than $i$ and $j$ are replaced, in each class, by their mean.
\item If $i$ and $j$ are in the same class, $\pi_i$ and $\pi_j$ are replaced by their mean.
\end{enumerate}
\end{lemma}
\begin{proof}
We have $K=\sum_r\tau_r(N_r-g_r)$ by \eqref{Kstar}, which is fixed.

\emph{The equations of the classes.} Let $i$ be a leaf of class $r$. As in Step 2 of the proof of Theorem \ref{thstar}(c), equation \eqref{s5} gives $m_i(W_r+\pi_i)=\tau_rW_r+\sum_l\pi_la_{il}m_l-\frac12\pi_i\tau_r$. So
\begin{equation}\label{r7}
m_i+\tfrac12\tau_r=\frac{C_r}{W_r+\pi_i}.
\end{equation}
We multiply by $\pi_i$ and add over the class. This gives $\sum_{l\in r}\pi_lm_l=\Lambda_rC_r-\frac12\tau_rg_r$, and therefore
\begin{equation}\label{r8}
C_r=C^0_r+\sum_{r'}a_{rr'}\Lambda_{r'}C_{r'},\qquad C^0_r=\frac32\tau_rW_r-\frac12\sum_{r'}a_{rr'}\tau_{r'}g_{r'} .
\end{equation}
The numbers $W_r$ and $C^0_r$ do not change in (a) and (b), and $C_r>0$.

\emph{A comparison.} If numbers $\Delta_r$ satisfy $\Delta_r\ge\sum_{r'}a_{rr'}\Lambda_{r'}\Delta_{r'}$ for all $r$, then $\Delta_r\ge0$ for all $r$. To see this, note that $\Lambda_{r'}W_{r'}\le g_{r'}$, so $\sum_{r'}a_{rr'}\Lambda_{r'}W_{r'}\le W_r-\pi_0<W_r$. Let $-b$ be the smallest of the numbers $\Delta_r/W_r$, attained at $r$, and suppose that $b>0$. Then $\Delta_r\ge-b\sum_{r'}a_{rr'}\Lambda_{r'}W_{r'}>-bW_r$, a contradiction. This holds for the numbers $\Lambda_r$ of any masses with the given $\pi_0$ and $g_r$.

Let $\Lambda_r,C_r$ belong to the masses before a change and $\Lambda'_r,C'_r$ to those after it. For fixed $W_r$ the function $b/(W_r+b)$ is concave in $b\ge0$, so $\Lambda'_r\ge\Lambda_r$ in both cases. By \eqref{r8} the differences $\Delta_r=C'_r-C_r$ satisfy
\begin{equation}\label{r9}
\Delta_r=\sum_{r'}a_{rr'}\Lambda'_{r'}\Delta_{r'}+\sum_{r'}a_{rr'}(\Lambda'_{r'}-\Lambda_{r'})C_{r'} .
\end{equation}
As the last sum is nonnegative, the comparison gives $\Delta_r\ge0$, that is, $C'_r\ge C_r$ for all $r$.

\emph{Case (a).} The masses $\pi_i$ and $\pi_j$ do not change. By \eqref{r7} the numbers $m_i$ and $m_j$ do not decrease, and by \eqref{s1} also $m(i,j)$ does not decrease.

\emph{Case (b).} Let $r$ be the class of $i$ and $j$, and let $\Lambda_{ij}=\pi_i/(W_r+\pi_i)+\pi_j/(W_r+\pi_j)$. By \eqref{s1} and \eqref{r7}
\[m(i,j)=\tfrac12\bigl(m_i+\tfrac12\tau_r\bigr)+\tfrac12\bigl(m_j+\tfrac12\tau_r\bigr)=\frac{C_r(2-\Lambda_{ij})}{2W_r},\]
because $1/(W_r+b)=(1-b/(W_r+b))/W_r$. Let $\Lambda'_{ij}$ be the value of $\Lambda_{ij}$ after the change. Then $\Lambda'_r-\Lambda_r=\Lambda'_{ij}-\Lambda_{ij}\ge0$, while $\Lambda'_{r'}=\Lambda_{r'}$ for $r'\ne r$, and $\Lambda'_r\ge\Lambda'_{ij}$. As all differences $\Delta_{r'}$ are nonnegative and $a_{rr}=\frac12$, we get $\Delta_r\ge\frac12\Lambda'_{ij}\Delta_r+\frac12(\Lambda'_{ij}-\Lambda_{ij})C_r$ from \eqref{r9}. So
\[C'_r(2-\Lambda'_{ij})=C_r(2-\Lambda'_{ij})+\Delta_r(2-\Lambda'_{ij})\ge C_r(2-\Lambda'_{ij})+(\Lambda'_{ij}-\Lambda_{ij})C_r=C_r(2-\Lambda_{ij}).\qedhere\]
\end{proof}

\subsection{The 28 cases}

Let there be at most three classes. By Section \ref{maxpair} and Lemma \ref{equalize}, applied first with (b) and then with (a), it is enough to prove $m(i,j)\le K$ for the pairs of leaves $i\ne j$ with the following properties: the leaves other than $i$ and $j$ have equal masses within each class, and $\pi_i=\pi_j$ if $i$ and $j$ are in the same class. Such a star with its pair is described as follows.
\begin{itemize}
\item \emph{Where the pair lies.} Either $i$ and $j$ are in the same class, which we call class 1, or they are in two classes, which we call class 1 and class 2.
\item \emph{The other leaves.} A class that contains $i$ or $j$ has either no other leaves or at least one. Every other class has at least one leaf, and all its leaves are other leaves.
\item \emph{The order of the times.} The classes are ordered by their times $\tau_r$. If $i$ and $j$ are in class 1, the remaining classes play the same role, so we number them such that their times increase. If $i$ and $j$ are in classes 1 and 2, we exchange the names of $i$ and $j$ if necessary and assume $\tau_1<\tau_2$.
\end{itemize}
If the pair is in class 1, the number of orders is the number of classes, given by the position of class 1, and there are 2 choices for the other leaves. These are $2+4+6=12$ cases for one, two and three classes. If the pair is in classes 1 and 2, there is 1 order for two classes, there are 3 orders for three classes, given by the position of class 3, and there are 4 choices for the other leaves. These are $4+12=16$ cases. So the list has 28 cases, and it is complete. In each case we prove the inequality also for equal times, that is, with $\le$ in place of $<$.

\subsection{The inequality as a polynomial}

\emph{Variables.} From here on the masses need not have the sum 1; let $P$ be their sum, $w$ the mass of the centre and $p_i$, $p_j$ the masses of $i$ and $j$. The first variables are $w$ and either the sum $p_i+p_j$, if the pair is in class 1, or $p_i$ and $p_j$, if it is in classes 1 and 2. Let further the total mass of the other leaves of a class and their number, written as $1+N'_r$ with $N'_r\ge0$, be given for each class $r$ that has other leaves. The times in increasing order are $\tau'_1$, $\tau'_1+\tau'_2$, $\tau'_1+\tau'_2+\tau'_3$ with $\tau'_k\ge0$. These are at most 12 variables, all nonnegative. The integers $N'_r=0,1,2,\dots$ are the ones that occur, but we prove the final inequality for all real $N'_r\ge0$. So the number of leaves is not bounded.

\emph{Blocks.} The leaves fall into at most 5 blocks of leaves with equal times and equal masses: the pair, as one block of 2 leaves or as two blocks of 1 leaf, and the other leaves of each class. The indices $b$ and $b'$ denote blocks in this section. Let the block $b$ have $N_b$ leaves, the holding time $\tau_b$ and the total mass $g_b$, so $P=w+\sum_bg_b$. The system \eqref{s5} has a unique solution, as shown below. So $m_i$ has the same value for all leaves of a block, which we call $m_b$. Let
\[a_{bb'}=\frac{\tau_b}{\tau_b+\tau_{b'}},\qquad W_b=w+\sum_{b'}a_{bb'}g_{b'} .\]
As in the proof of \eqref{r7}, equation \eqref{s5} for a leaf of the block $b$, multiplied by $P$ and $N_b$, is
\begin{equation}\label{r10}
(N_bW_b+g_b)m_b-N_b\sum_{b'}a_{bb'}g_{b'}m_{b'}=\tau_b\bigl(N_bW_b-\tfrac12g_b\bigr).
\end{equation}
Let $A$ be the matrix of this system, after the row $b$ has been multiplied by $2\prod(\tau_r+\tau_{r'})$, where $r$ is the class of the block $b$ and the product is over the other classes $r'$. Let $\mathbf r$ be the vector of the right sides after the same multiplication. All entries are polynomials with integer coefficients.

\emph{The denominator is positive.} Off the diagonal the entries of $A$ are nonpositive. By \eqref{r10} the sum of the row $b$ is the positive factor of the row times $N_bw+g_b$, so it is positive. Hence $A$ is strictly diagonally dominant with a positive diagonal, and $\det A>0$. For the same reason the system \eqref{s5} for the single leaves, with $N_b=1$ in \eqref{r10}, has a unique solution.

\emph{The numerator.} By \eqref{Kstar} we have $PK=\sum_b\tau_b(N_bP-g_b)$. By \eqref{s1}
\[\delta\,(K-m(i,j))=\frac{\delta PK-\delta'}P-\mathbf d\cdot\mathbf m ,\]
where $\mathbf m$ is the vector of the numbers $m_b$, and
\begin{align*}
\delta&=2,&\delta'&=P\tau_1,&\mathbf d&=(2,0,\dots,0)&&\text{if the pair is one block,}\\
\delta&=\tau_1+\tau_2,&\delta'&=P\tau_1\tau_2,&\mathbf d&=(\tau_1,\tau_2,0,\dots,0)&&\text{if it is two blocks.}
\end{align*}
Let $R$ be the determinant of the matrix $A$ with the additional column $P\,\mathbf r$ on the right, the additional row $\mathbf d$ below, and $\delta PK-\delta'$ in the corner. Since $A\mathbf m=\mathbf r$, we have $R=\det A\cdot(\delta PK-\delta'-P\,\mathbf d\cdot\mathbf m)$, so
\begin{equation}\label{r11}
R=\delta\,P\det A\,(K-m(i,j)).
\end{equation}
Hence $m(i,j)\le K$ if $R\ge0$. The determinant $R$ has size at most 6.

\subsection{The certificates}

\emph{The rule.} Let $R=\sum_{\mathbf a}r_{\mathbf a}X^{\mathbf a}$, where $X^{\mathbf a}$ is the monomial with the vector $\mathbf a$ of exponents in the variables above. For each negative term $r_{\mathbf c}X^{\mathbf c}$ the program lists pairs $(\mathbf a,\mathbf b)$ of vectors of exponents with $\mathbf a+\mathbf b=2\mathbf c$ and $r_{\mathbf a},r_{\mathbf b}>0$, and for each pair an integer $k$ and a weight $\upsilon>0$. The sum of the weights in the list is at least 1. For nonnegative variables $X^{\mathbf c}$ is the geometric mean of $X^{\mathbf a}$ and $X^{\mathbf b}$, so
\begin{equation}\label{amgm}
\upsilon|r_{\mathbf c}|X^{\mathbf c}\le\tfrac12\upsilon|r_{\mathbf c}|\bigl(2^kX^{\mathbf a}+2^{-k}X^{\mathbf b}\bigr).
\end{equation}
For each $\mathbf a$ with $r_{\mathbf a}>0$ the program adds all the coefficients with which $X^{\mathbf a}$ occurs on the right sides of \eqref{amgm}, over all negative terms, and checks that the sum is at most $r_{\mathbf a}$. Then the negative terms add up to at least $-\sum r_{\mathbf a}X^{\mathbf a}$, where the sum is over the vectors with $r_{\mathbf a}>0$. So $R\ge0$. The weights are multiples of $2^{-40}$ and $|k|\le20$, so after multiplication by a power of 2 all conditions are inequalities between integers.

\emph{Two cases with other variables.} In two cases the program first changes variables. The polynomials then have no negative coefficients at all, so $R\ge0$ is clear.
\begin{itemize}
\item The pair is in class 1, which has no other leaves, and $\tau_2\le\tau_3\le\tau_1$. In each block we write the total mass as $g_b=N_b\tau_bc_b$, so $c_b\ge0$ is the mass of a leaf divided by its holding time, which is its conductance to the centre. All holding times of a star are positive, so every star has this form. Let $c_2$ and $c_3$ belong to the other leaves of classes 2 and 3. Then either $c_2\ge c_3$ or $c_3\ge c_2$, and the difference is taken as a new variable in place of the larger number. The two polynomials have 22695 and 24897 terms.
\item The pair is in classes 1 and 2, which have no other leaves, and $\tau_3\le\tau_1\le\tau_2$. Either $p_i\ge p_j$ or $p_j\ge p_i$, and again the difference replaces the larger number. The two polynomials have 3336 and 3292 terms.
\end{itemize}

\emph{The program.} The program \texttt{check\_rates.py} generates the list of the 28 cases by the rule above, computes $R$ as the determinant with integer coefficients, and checks the conditions in integers. For all cases they hold. So $R\ge0$, and $m(i,j)\le K$ by \eqref{r11}. Table \ref{tabrates} gives a summary. The pairs, the integers $k$ and the weights are found by a search in floating point. The proof does not depend on how they are found, since the check is exact.\qed

\begin{table}[ht]
\centering
\begin{tabular}{@{}llrrr@{}}
\toprule
pair & classes & cases & terms of $R$, at most & negative terms, at most\\
\midrule
in one class & 1 & 2 & 28 & 0\\
in one class & 2 & 4 & 1137 & 28\\
in one class & 3 & 6 & 105014 & 3733\\
in two classes & 2 & 4 & 6115 & 85\\
in two classes & 3 & 12 & 668787 & 13710\\
\bottomrule
\end{tabular}
\caption{The 28 cases. The program prints the numbers for each case. In the two cases with other variables they refer to the new variables.}
\label{tabrates}
\end{table}

\subsection{The constant 1 cannot be lowered}

For $N=1$ we have $m(0,1)=K$. For every $N\ge2$ there are stars as in Theorem \ref{thrates} for which $m(0,1)/K$ is as close to 1 as we like. To see this, fix $\pi_1$ and $\tau_1$, and let the leaves $2,\dots,N$ have equal masses and equal times that both tend to 0. Then $\pi_0\to1-\pi_1$ and $K\to(1-\pi_1)\tau_1$. The mean meeting times stay bounded, because $m\le K$. So \eqref{s5} for $i=1$ gives $\pi_1m_1+(1-\pi_1)(m_1-\tau_1)\to0$, that is, $m_1\to(1-\pi_1)\tau_1$.

\section{All chains}\label{all}

In this section we prove Theorem \ref{thall}. The proof combines two bounds. The first follows the two walks until their laws are nearly bounded with respect to $\pi$. The second starts from the level laws of \cite{loevseth}. Both depend only on two numbers, $s$ and $\theta$. That one of the two bounds is good enough for each pair $(s,\theta)$ is a finite statement, Proposition \ref{finite}, and this step is proved by a computer program in ball arithmetic.

For $n=2$ we have $m(x,y)=K$ if $x\ne y$. So let $n\ge3$. We scale time so that $K=1$, and put
\[\theta_k=\sum_{j\le k}\frac1{\lambda_j},\qquad\theta=\theta_1=\frac1{\lambda_1},\qquad\text{so that }\theta_{n-1}=1\text{ and }0<\theta<1 .\]
By \eqref{Mhalf} there is a number $s\in[0,1]$ with $M=\frac12(1-s^2)$. Then \eqref{energy} and \eqref{CS} read $\DD(\mw,\mw)=\frac12s^2$ and
\begin{equation}\label{g3}
\Bigl|\sum_z(\pi_z-\nu_z)f(z,z)\Bigr|\le\frac s{\sqrt2}\,\DD(f,f)^{1/2}\qquad\text{for every $f$.}
\end{equation}
For real numbers $a$, $a'$, $b$ the differences $a\wedge b-a'\wedge b$ and $a-a'$ do not have opposite signs, and the first is not larger in absolute value. It follows that
\begin{equation}\label{g4}
\D(a\wedge b,a\wedge b)\le\D(a,a\wedge b)\quad\text{for functions $a$ and numbers $b$, and likewise for }\DD .
\end{equation}

\begin{lemma}\label{l1}
Let $a\ge0$ and $b\ge0$ be functions on $V$ with $-Qa\le b$ and $\pi(b)\le1$. Then $\pi(a)-\nu(a)\le s\sqrt{\pi(a)}$.
\end{lemma}
\begin{proof}
As in the proof of \cite[Proposition 4.3]{loevseth}, let $f(u,v)=a(u)\wedge a(v)$. By symmetry and \eqref{g4}
\begin{align*}
\DD(f,f)&=2\sum_v\pi_v\D(a\wedge a(v),a\wedge a(v))\le2\sum_v\pi_v\D(a,a\wedge a(v))\\
&\le2\sum_v\pi_v\,\pi\bigl(b\cdot(a\wedge a(v))\bigr)\le2\sum_v\pi_va(v)=2\pi(a).
\end{align*}
Now use \eqref{g3} with $f(z,z)=a(z)$.
\end{proof}

\subsection{Level laws}

For a state $x$ let $\mu_{n-1}$ be the point mass at $x$, and let $\mu_{k-1}=\mu_k+\mu_kQ/\lambda_k$ for $k=n-1,\dots,1$. So $\mu_k=\mu_{n-1}\prod_{j>k}(1+Q/\lambda_j)$. The $\mu_k$ are probability laws, and $\mu_0=\pi$; this is used in the proof of \cite[Proposition 4.4]{loevseth}. Here the total mass is 1 because the rows of $Q$ have the sum 0, and $\mu_0=\pi$ because the product over all $j$ removes all eigenfunctions except the constants.

If some eigenvalues are equal, $\mu_k\ge0$ follows from the case of different eigenvalues by continuity. Indeed, fix $\pi$. The discriminant of the characteristic polynomial of $Q$ is a polynomial in the conductances $\pi_xQ(x,y)$, $x<y$, for some order of the states. It is not the zero polynomial, because the eigenvalues of a birth-death chain are different. So $Q$ is a limit of irreducible reversible generators with the same $\pi$ and different eigenvalues, and the ordered eigenvalues depend continuously on $Q$.

Let $\rho_k(z)=\mu_k(z)/\pi_z$. By reversibility
\begin{equation}\label{g5}
Q\rho_k=\lambda_k(\rho_{k-1}-\rho_k)\quad\text{for }k\ge1,\qquad\rho_0=1,\qquad\rho_{n-1}(z)=\ind{z=x}/\pi_x .
\end{equation}
Let $F_k=\sum_u\mu_k(u)F(u)$.

\begin{lemma}\label{l2}
We have $F_k\le M+\min(\theta_k,s\sqrt{\theta_k})$. In particular $F(x)\le M+s$ for every $x$.
\end{lemma}
\begin{proof}
Let $a_k=\sum_{1\le j\le k}\rho_j/\lambda_j\ge0$. Then $\pi(a_k)=\theta_k$, and $Qa_k=\rho_0-\rho_k=1-\rho_k$ by \eqref{g5}. By \eqref{Frep} we have $F_k=M-\nu(b)$ with $b(z)=\sum_u\mu_k(u)G(u,z)$. Here $Qb=1-\rho_k$ and $\pi(b)=0$, and $a_k-\theta_k$ has the same two properties. So $b=a_k-\theta_k$ and
\begin{equation}\label{g6}
F_k=M+\theta_k-\nu(a_k).
\end{equation}
As $\nu(a_k)\ge0$, we get $F_k\le M+\theta_k$. As $-Qa_k\le\rho_k$ and $\pi(\rho_k)=1$, Lemma \ref{l1} gives $\theta_k-\nu(a_k)\le s\sqrt{\theta_k}$. For $k=n-1$ we have $F_k=F(x)$ and $\theta_k=1$.
\end{proof}

\subsection{The mass above a level}

Fix a number $L>1$. For a state $x$ let $p^L_t(x,z)=p_t(x,z)\wedge L$ and $e_t(x)=\sum_z\pi_z(p_t(x,z)-L)^+$. So $\pi(p^L_t(x,\cdot))=1-e_t(x)$. Put
\begin{equation}\label{eta}
\eta=\Biggl(\frac s2+\sqrt{\frac{s^2}4+\frac{M+2s}{4(L-1)}}\,\Biggr)^2 .
\end{equation}
For a function $a$ on $V$ let $\Var(a)=\pi(a^2)-\pi(a)^2$.

\begin{lemma}\label{l3}
The function $e_t(x)$ of $t$ does not increase, and $\int_0^\infty e_t(x)\,dt\le\eta$.
\end{lemma}
\begin{proof}
Let $a(z)=\int_0^\infty(p_t(x,z)-L)^+dt$. The integral is finite, because $p_t\to1<L$. The function $(b-L)^+$ of $b$ is convex, and its right derivative is $\ind{b\ge L}$. Hence $Q(p_t-L)^+\ge\ind{p_t\ge L}Qp_t=\frac d{dt}(p_t-L)^+$ for almost all $t$, where $p_t=p_t(x,\cdot)$. Taking the mean with respect to $\pi$ gives $0\ge\frac d{dt}e_t(x)$, the first claim. Integration over $t$ gives $Qa\ge-(p_0-L)^+$. The function $(p_0-L)^+$ is 0 outside $x$, and its mean is at most $\pi_x/\pi_x=1$. So Lemma \ref{l1} applies to $a$, and it gives $\pi(a)\le s\sqrt{\pi(a)}+\nu(a)$, where $\pi(a)=\int_0^\infty e_t(x)\,dt$. For real $b$ and $b'>0$ we have $(b-b')^+\le b^2/(4b')$. Taking $b=p_t(x,z)-1$ and $b'=L-1$ gives
\[\nu(a)\le\sum_z\nu_z\int_0^\infty\frac{(p_t(x,z)-1)^2}{4(L-1)}\,dt=\frac{2F(x)-M}{4(L-1)}\le\frac{M+2s}{4(L-1)}\]
by \eqref{norm} and Lemma \ref{l2}. Solving the quadratic inequality for $\sqrt{\pi(a)}$ gives $\pi(a)\le\eta$.
\end{proof}

\begin{lemma}\label{l4}
We have $\int_0^\infty\Var(p^L_t(x,\cdot))\,dt\le\theta(L-\frac12)$.
\end{lemma}
\begin{proof}
Let $\Psi(b)=\int_0^b\min(b',L)\,db'$ for $b\ge0$, and write $p_t=p_t(x,\cdot)$ and $p^L_t=p^L_t(x,\cdot)$. Then
\[\frac d{dt}\pi(\Psi(p_t))=\pi(p^L_t\,Qp_t)=-\D(p^L_t,p_t)\le-\D(p^L_t,p^L_t)\le-\lambda_1\Var(p^L_t)\]
by \eqref{g4} and the spectral gap. Moreover $\pi(\Psi(p_0))\le L\,\pi(p_0)=L$, and $\pi(\Psi(p_t))\ge\Psi(1)=\frac12$, because $\Psi$ is convex and $\pi(p_t)=1$.
\end{proof}

\begin{lemma}\label{l5}
Let $a$ and $b$ be functions on $V$ with $\pi(a),\pi(b)\in[0,1]$. Then
\[\langle a\otimes b,m\rangle\le\pi(a)\pi(b)M+\frac s{\sqrt2}\sqrt{\theta\bigl(\Var(a)+\Var(b)+\tfrac12\Var(a)\Var(b)\bigr)}+\tfrac12\theta\sqrt{\Var(a)\Var(b)}.\]
\end{lemma}
\begin{proof}
Let $a'=a-\pi(a)$ and $b'=b-\pi(b)$. Then $a\otimes b-\pi(a)\pi(b)=\pi(b)(a'\otimes1)+\pi(a)(1\otimes b')+a'\otimes b'$. The three terms are orthogonal and lie in three subspaces that $Q_1+Q_2$ maps to themselves. On the first two the eigenvalues of $-(Q_1+Q_2)$ are at least $\lambda_1$, on the third at least $2\lambda_1$. So $a\otimes b-\pi(a)\pi(b)=-(Q_1+Q_2)f$ for a function $f$ with
\[\DD(f,f)\le\theta\bigl(\pi(b)^2\Var(a)+\pi(a)^2\Var(b)\bigr)+\tfrac12\theta\Var(a)\Var(b).\]
We have $\langle a\otimes b-\pi(a)\pi(b),\mw\rangle=\DD(f,\mw)\le\frac s{\sqrt2}\DD(f,f)^{1/2}$ by the Cauchy-Schwarz inequality, and the mean $\langle1,\mw\rangle$ is $M$. Finally $m=\mw-\frac12G$, and
\[-\tfrac12\langle a\otimes b,G\rangle=-\tfrac12\langle a'\otimes b',G\rangle\le\tfrac12\theta\sqrt{\Var(a)\Var(b)},\]
because the operator with the kernel $G(u,v)\pi_v$ has the eigenvalues 0 and $1/\lambda_j\le\theta$.
\end{proof}

\begin{proposition}\label{pB}
Let $L>1$, $t_*>\eta$ and $\omega=\theta(L-\frac12)/t_*$. Then for all $x$ and $y$
\[m(x,y)\le B(s,\theta;L,t_*):=M+\frac{\frac12t_*+\frac s{\sqrt2}\sqrt{\theta(2\omega+\frac12\omega^2)}+\frac12\theta\omega}{(1-\eta/t_*)^2}.\]
\end{proposition}
\begin{proof}
Let $m_*$ be the maximum of $m$, attained at $(x,y)$. By \eqref{Qm}, for every $t\ge0$,
\[m(x,y)\le t+\langle p_t(x,\cdot)\otimes p_t(y,\cdot),m\rangle .\]
The function $p_t(x,\cdot)\otimes p_t(y,\cdot)-p^L_t(x,\cdot)\otimes p^L_t(y,\cdot)$ is nonnegative and has the mean $\bar e_t:=1-(1-e_t(x))(1-e_t(y))\in[0,1]$. There we use $m\le m_*$, and for $p^L_t(x,\cdot)\otimes p^L_t(y,\cdot)$ we use Lemma \ref{l5}. Let $\omega_t=\frac12\bigl(\Var(p^L_t(x,\cdot))+\Var(p^L_t(y,\cdot))\bigr)$. The geometric mean of the two variances is at most $\omega_t$, so
\[m_*-M\le t+\bar e_t(m_*-M)+\frac s{\sqrt2}\sqrt{\theta\bigl(2\omega_t+\tfrac12\omega_t^2\bigr)}+\tfrac12\theta\omega_t .\]
Take the mean over $t\in[0,t_*]$. By Lemma \ref{l3} the functions $1-e_t(x)$ and $1-e_t(y)$ do not decrease in $t$, so by Chebyshev's inequality for two monotone functions the mean of $1-\bar e_t$ is at least the product of their means, and this is at least $(1-\eta/t_*)^2$. Note that $m_*\ge M$. By Lemma \ref{l4} the mean of $\omega_t$ is at most $\omega$. The function $\sqrt{2b+\frac12b^2}=\sqrt{\frac12((b+2)^2-4)}$ is concave and increasing for $b\ge0$, so the mean of the square root is at most its value at $\omega$. Hence
\[(1-\eta/t_*)^2(m_*-M)\le\tfrac12t_*+\frac s{\sqrt2}\sqrt{\theta\bigl(2\omega+\tfrac12\omega^2\bigr)}+\tfrac12\theta\omega .\qedhere\]
\end{proof}

\subsection{The gain at the levels}

Let $x$ and $y$ be two states. Denote by $\mu_k,\rho_k,F_k$ the objects above for $x$, and by $\mu'_k,\rho'_k,F'_k$ those for $y$. Let $m_{k,l}=\langle\rho_k\otimes\rho'_l,m\rangle=\sum_{u,v}\mu_k(u)\mu'_l(v)m(u,v)$. By \eqref{g5} and \eqref{Qm}, for $k,l\ge1$,
\begin{equation}\label{g7}
\lambda_k(m_{k-1,l}-m_{k,l})+\lambda_l(m_{k,l-1}-m_{k,l})=\langle\rho_k\otimes\rho'_l,(Q_1+Q_2)m\rangle=-1+\nu(\rho_k\rho'_l)\ge-1 .
\end{equation}
As in the remark after the proof of \cite[Proposition 4.4]{loevseth}, let two independent level processes run down from level $n-1$ to 0, where level $k$ is left at rate $\lambda_k$, to level $k-1$. Let $T_1$ and $T_2$ be the times at which they reach 0, and let $J\ge1$ be the level of the other process at the time $T_1\wedge T_2$. Given $J$, the other process needs a further time of mean $\theta_J$. So $\E|T_1-T_2|=\E\theta_J$. As $\E T_1=\E T_2=1$, we have $\E(T_1\wedge T_2)=1-\frac12\E\theta_J$.

We have $J=1$ exactly if both processes are at level 1 at some time. We stop the pair at this time, or at $T_1\wedge T_2$ if there is no such time. From $(1,1)$ the time to $T_1\wedge T_2$ has the mean $\theta/2$. The value of $m_{k,l}$ at the stopping time is $m_{1,1}$, or one of $m_{0,J}=F'_J$ and $m_{J,0}=F_J$. By \eqref{g7} the number $m(x,y)=m_{n-1,n-1}$ is at most the mean stopping time plus the mean of this value. So
\begin{equation}\label{g8}
m(x,y)\le\tfrac32-\E\gamma_J ,
\end{equation}
where $\gamma_1=\frac12+\theta-m_{1,1}$, and for $k\ge2$ the gain $\gamma_k$ is $\frac12+\frac12\theta_k$ minus a mean of $F_k$ and $F'_k$. Let
\[\psi(b)=\tfrac12(s^2-b)\quad\text{for }0\le b\le s^2,\qquad\psi(b)=\tfrac12(\sqrt b-s)^2\quad\text{for }b\ge s^2 .\]

\begin{lemma}\label{l7}
We have $\gamma_k\ge\psi(\theta_k)$ for all $k\ge1$. The function $\psi$ is convex and nonnegative, and $\psi(b)\ge\frac12(s^2-b)$ for all $b\ge0$.
\end{lemma}
\begin{proof}
As $M=\frac12(1-s^2)$, Lemma \ref{l2} gives, for $k\ge2$,
\[\gamma_k\ge\tfrac12s^2+\tfrac12\theta_k-\min(\theta_k,s\sqrt{\theta_k})=\max\bigl(\tfrac12(s^2-\theta_k),\tfrac12(\sqrt{\theta_k}-s)^2\bigr).\]
By \eqref{g7} for $k=l=1$ we have $m_{1,1}\le\frac12\theta+\frac12(F_1+F'_1)$, so $\gamma_1\ge\frac12+\frac12\theta-\frac12(F_1+F'_1)$, and the same bound follows. For $b\ge0$ we have $b\le s\sqrt b$ exactly if $b\le s^2$. So the maximum of $\frac12(s^2-b)$ and $\frac12(\sqrt b-s)^2=\frac12(b-2s\sqrt b+s^2)$ is $\psi(b)$. Both functions are convex, so $\psi$ is convex.
\end{proof}

\paragraph{The law of $J$.} From here to the end of Section \ref{all} the symbol $\uppi$ denotes the circle number $3.14159\dots$, while $\pi$ is still the stationary law. Let
\[\xi=\lambda_1\Bigl(\sum_{j\ge2}\lambda_j^{-2}\Bigr)^{1/2},\qquad\erfcx(\xi)=e^{\xi^2}\frac2{\sqrt\uppi}\int_\xi^\infty e^{-b^2}db .\]
As $\sum_{j\ge2}\lambda_j^{-2}\le\theta\sum_{j\ge2}1/\lambda_j=\theta(1-\theta)$, we have $0<\xi^2\le(1-\theta)/\theta$. Let $\kappa_j=\prod_{1\le i<j}(2i+1)/(2i)$, so $\kappa_1=1$ and $\kappa_2=\frac32$. Let $\ell(\xi)=\xi^2/(1+\xi)$ for $0\le\xi<1$, and $\ell(\xi)=\kappa_j-1$ for integers $j\ge2$ and $j-1\le\xi^2<j$. The function $\ell$ does not decrease.

\begin{lemma}\label{l8}
Let $\bar\theta=\E\theta_J$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Pr(J=1)\ge\erfcx(\xi)$.
\item $\bar\theta\le\theta\sqrt{4(1+\xi^2)/\uppi}\le\sqrt{4\theta/\uppi}$.
\item $\bar\theta\ge\theta(1+\ell(\xi))$.
\end{enumerate}
\end{lemma}
\begin{proof}
The difference $T_1-T_2$ is a sum of independent terms $(\mathsf e_j-\mathsf e'_j)/\lambda_j$, where $\mathsf e_j$ and $\mathsf e'_j$ are exponential with mean 1. The characteristic function of $\mathsf e_j-\mathsf e'_j$ is $1/(1+b^2)=\E e^{-b^2\mathsf e_j}$. So $\mathsf e_j-\mathsf e'_j$ has the law of $\sqrt{2\mathsf e_j}\,\mathsf n$ with a standard normal $\mathsf n$ independent of $\mathsf e_j$. Hence, given all $\mathsf e_j$, the difference $T_1-T_2$ can be taken to be centred normal with variance $2\sum_j\mathsf e_j\lambda_j^{-2}$. As $\E|\mathsf n|=\sqrt{2/\uppi}$,
\begin{equation}\label{g9}
\bar\theta=\E|T_1-T_2|=\frac2{\sqrt\uppi}\,\E\sqrt{\textstyle\sum_j\mathsf e_j\lambda_j^{-2}} .
\end{equation}

(a) Let $T'_1$ and $T'_2$ be the times at which the two processes reach level 1. Then $J=1$ exactly if the first process that reaches level 1 is still there when the other one comes. So $\Pr(J=1)=\E e^{-\lambda_1|T'_1-T'_2|}$. In the same way $T'_1-T'_2$ is, given $\mathsf y=\sum_{j\ge2}\mathsf e_j\lambda_j^{-2}$, centred normal with variance $2\mathsf y$. For $b\ge0$ we have $\E e^{-b|\mathsf n|}=\erfcx(b/\sqrt2)$. So $\Pr(J=1)=\E\erfcx(\lambda_1\sqrt{\mathsf y})$. Now
\[\erfcx(\sqrt b)=\frac1\uppi\int_0^\infty\frac{e^{-bb'}}{\sqrt{b'}\,(1+b')}\,db'\]
is a convex function of $b\ge0$, and $\lambda_1^2\E\mathsf y=\xi^2$. Jensen's inequality gives (a).

(b) By \eqref{g9} and Jensen's inequality $\bar\theta\le\frac2{\sqrt\uppi}(\sum_j\lambda_j^{-2})^{1/2}=\frac2{\sqrt\uppi}\theta\sqrt{1+\xi^2}$, and $\theta^2(1+\xi^2)\le\theta$.

(c) By \eqref{g9} we have $\bar\theta=\mathcal W(\lambda_1^{-2},\dots,\lambda_{n-1}^{-2})$ with $\mathcal W(b_1,\dots,b_{n-1})=\frac2{\sqrt\uppi}\E\sqrt{\sum_j\mathsf e_jb_j}$. The function $\mathcal W$ is concave, symmetric and increasing in each $b_j$. On the polytope of all vectors with $0\le b_j\le\theta^2$ and $\sum_jb_j=\theta^2(1+\xi^2)$ it takes its minimum at a vertex. There at most one $b_j$ is different from 0 and $\theta^2$. If $\xi<1$, the coordinates of the vertex which are not 0 are $\theta^2$ and $\theta^2\xi^2$. Then the minimum is $\E|\theta\,\mathsf d_1+\theta\xi\,\mathsf d_2|$ with independent $\mathsf d_1,\mathsf d_2$ with the law of $\mathsf e_1-\mathsf e'_1$. For different $a,b>0$ and real $b'$
\[\frac1{(1+a^2b'^2)(1+b^2b'^2)}=\frac1{a^2-b^2}\Bigl(\frac{a^2}{1+a^2b'^2}-\frac{b^2}{1+b^2b'^2}\Bigr),\]
so $\E|a\,\mathsf d_1+b\,\mathsf d_2|=(a^3-b^3)/(a^2-b^2)=(a^2+ab+b^2)/(a+b)$. For $a=\theta$ and $b=\theta\xi$ this is $\theta(1+\xi^2/(1+\xi))$. If $\xi^2\ge j-1$ with an integer $j\ge2$, then at least $j$ coordinates of the vertex are $\theta^2$. So, with the gamma function $\Gamma$,
\[\bar\theta\ge\frac2{\sqrt\uppi}\,\theta\,\E\sqrt{\mathsf e_1+\dots+\mathsf e_j}=\theta\,\frac2{\sqrt\uppi}\,\frac{\Gamma(j+\frac12)}{\Gamma(j)}=\theta\kappa_j .\qedhere\]
\end{proof}

\subsection{Level 1}

\begin{proposition}\label{p9}
We have $\gamma_1\ge\frac7{100}\theta$.
\end{proposition}
\begin{proof}
Let $\rho=\rho_1$ and $\rho'=\rho'_1$. By \eqref{g5} we have $Q(\rho-1)=-\lambda_1(\rho-1)$, and $\pi(\rho-1)=0$. If $\lambda_1<\lambda_2$, then $\rho=1+c\varphi$ and $\rho'=1+c'\varphi$, where $\varphi$ is an eigenfunction for $\lambda_1$ with $\pi(\varphi^2)=1$. If $\lambda_1=\lambda_2$, then $\mu_1=\mu_{n-1}\prod_{j\ge2}(1+Q/\lambda_j)=\pi$, because the product also removes the eigenfunctions for $\lambda_1$. So then the same holds with $c=c'=0$. By exchanging $x$ and $y$ we may assume $|c'|\le|c|$.

Let $\sh=s/\sqrt\theta$, $U=1-\nu(\rho)=-c\,\nu(\varphi)$ and $U'=1-\nu(\rho')=-c'\,\nu(\varphi)$. As $\rho\ge0$, $U\le1$. By \eqref{g6} we have $F_1=M+\theta U$, and Lemma \ref{l2} gives $U\le\sh$. The same holds for $U'$. From \eqref{g7} for $k=l=1$ and $s^2=\theta\sh^2$ we get
\begin{equation}\label{g10}
\gamma_1=\tfrac12\theta\bigl[\sh^2+1-U-U'+\nu(\rho\rho')\bigr].
\end{equation}

\emph{Different signs, or $c'=0$.} Then one of $U$ and $U'$ is $\le0$ and the other is at most $\min(1,\sh)$, and $\nu(\rho\rho')\ge0$. The bracket is at least $\sh^2+1-\min(1,\sh)\ge\frac34$.

\emph{Equal signs.} Then $c'=\varsigma c$ with $0<\varsigma\le1$, $U'=\varsigma U$, $\rho'=1-\varsigma+\varsigma\rho$ and $\nu(\rho\rho')\ge\varsigma\nu(\rho^2)$. If $U\le0$, the bracket is at least 1. If $U>0$, it is at least $\sh^2+1-(1+\varsigma)U+\varsigma\nu(\rho^2)$. This is linear in $\varsigma$. For $\varsigma=0$ it is at least $\sh^2+1-\min(1,\sh)\ge\frac34$. For $\varsigma=1$ it is
\[\Omega=\sh^2+1-2U+\nu(\rho^2).\]
So it suffices to show that $\Omega\ge0.14$ if $U>0$.

\emph{The case $\sh\le1$.} Here $\Omega\ge1$. The function $f=\theta\bigl[\frac12c^2\varphi\otimes\varphi+c(\varphi\otimes1)+c(1\otimes\varphi)\bigr]$ satisfies $-(Q_1+Q_2)f=\rho\otimes\rho-1$, and $\DD(f,f)=\langle f,\rho\otimes\rho-1\rangle=\theta(\frac12c^4+2c^2)$. Moreover $\langle\rho\otimes\rho,G\rangle=c^2\theta$. As $m=\mw-\frac12G$, $\langle1,\mw\rangle=M$ and $s\le\sqrt\theta$,
\begin{align*}
\langle\rho\otimes\rho,m\rangle&\le M+\frac s{\sqrt2}\sqrt{\theta\bigl(\tfrac12c^4+2c^2\bigr)}-\tfrac12c^2\theta=M+\tfrac12s\sqrt\theta\,\sqrt{c^4+4c^2}-\tfrac12c^2\theta\\
&\le M+\tfrac12s\sqrt\theta\,(c^2+2)-\tfrac12c^2\theta\le M+s\sqrt\theta .
\end{align*}
The derivation of \eqref{g10} also holds for $y=x$, where $\rho'=\rho$ and $m_{1,1}=\langle\rho\otimes\rho,m\rangle$. So $\frac12\theta\Omega=\frac12+\theta-\langle\rho\otimes\rho,m\rangle$, and
\[\tfrac12\theta\Omega\ge\tfrac12+\theta-M-s\sqrt\theta=\tfrac12\theta(\sh^2+2-2\sh)\ge\tfrac12\theta .\]

\emph{The case $\sh>1$.} The numbers $U$ and $\Omega$ depend continuously on $c$. So we may make $|c|$ a little smaller and assume that $\rho=1+c\varphi>0$ and $U=1-\nu(\rho)>0$; what follows uses only that $\varphi$ is an eigenfunction for $\lambda_1$. The numbers $\pi_u\rho(u)$ form a probability law. Define $\alpha\in[0,1)$ by
\[1-\alpha=\sum_{u,v}\pi_u\rho(u)\,\pi_v\rho(v)\,\frac{\min(\rho(u),\rho(v))}{\max(\rho(u),\rho(v))}.\]

(i) \emph{We have $U^2\le\sh^2(1-\alpha/2)$.} Let $f(u,v)=\rho(u)\wedge\rho(v)$. By symmetry and \eqref{g4}
\[\DD(f,f)\le2\sum_v\pi_v\D(\rho,\rho\wedge\rho(v))=\lambda_1\sum_{u,v}\pi_u\pi_v(\rho(u)+\rho(v)-2)f(u,v).\]
As $(a+b)\min(a,b)=ab+\min(a,b)^2$ for real $a,b$, the right side is $\lambda_1(1+\langle f,f\rangle-2\langle f,1\rangle)$. Here $\langle f,f\rangle=1-\alpha$, and $\langle f,1\rangle\ge0$. So $\DD(f,f)\le\lambda_1(2-\alpha)$. By \eqref{g3} we have $U=\pi(\rho)-\nu(\rho)\le\frac s{\sqrt2}\sqrt{\lambda_1(2-\alpha)}=\sh\sqrt{1-\alpha/2}$.

(ii) There is a value $\rho_*$ of $\rho$ with $\sum_u\pi_u\rho(u)\min(\rho(u)/\rho_*,\rho_*/\rho(u))\ge1-\alpha$, because $1-\alpha$ is the mean of such sums over $\rho_*=\rho(v)$, where $v$ has the law with the weights $\pi_v\rho(v)$.

(iii) \emph{A function $\Phi$.} Consider the functions $f$ on $V\times V$ with
\[8\lambda_1f-(Q_1+Q_2)f\ge0\text{ everywhere, and }f(z,z)\ge\rho(z)^2\text{ for all }z .\]
They are nonnegative: at a pair where $f$ is minimal $(Q_1+Q_2)f\ge0$, so $f\ge0$ there. One of them is
\[Z(u,v)=\rho(u)\rho(v)+\tfrac19(\rho(u)+\rho(v))+\tfrac1{36}.\]
Indeed $(Q_1+Q_2)(\rho(u)\rho(v))=\lambda_1(\rho(u)+\rho(v)-2\rho(u)\rho(v))$ and $(Q_1+Q_2)(\rho(u)+\rho(v))=\lambda_1(2-\rho(u)-\rho(v))$, so
\[8\lambda_1Z-(Q_1+Q_2)Z=\lambda_1\bigl[10\rho(u)\rho(v)+(\rho(u)+\rho(v))\bigl(\tfrac89-1+\tfrac19\bigr)+\tfrac8{36}-\tfrac29\bigr]=10\lambda_1\rho(u)\rho(v)\ge0 .\]
Let $\Phi$ be the pointwise infimum of all these functions. The first condition says at each pair that a positive multiple of the value of $f$ there is at least a combination of the other values of $f$ with nonnegative coefficients. So both conditions pass to the infimum, and $\Phi$ is the smallest of these functions. Hence $0\le\Phi\le Z$ and
\[\rho(z)^2\le\Phi(z,z)\le\rho(z)^2+\tfrac29\rho(z)+\tfrac1{36}\le\bigl(\rho(z)+\tfrac16\bigr)^2 .\]
Let $\chi=8\lambda_1\Phi-(Q_1+Q_2)\Phi\ge0$. If $\chi>0$ at a pair $(u,v)$, then $u=v$ and $\Phi(u,u)=\rho(u)^2$. Otherwise we could make the value of $\Phi$ at this pair a little smaller: this decreases $\chi$ only at this pair, and both conditions still hold, a contradiction. So $\langle\chi,m\rangle=0$. As $\langle(Q_1+Q_2)\Phi,1\rangle=0$, we have $\langle\Phi,1\rangle=\frac18\theta\langle\chi,1\rangle$. By \eqref{Qm}
\[0\le8\lambda_1\langle\Phi,m\rangle=\langle(Q_1+Q_2)\Phi,m\rangle=\langle\Phi,(Q_1+Q_2)m\rangle=-\langle\Phi,1\rangle+\sum_z\nu_z\Phi(z,z).\]
With the bound for $\Phi(z,z)$ and $\nu(\rho)=1-U$,
\begin{equation}\label{g11}
\nu(\rho^2)+\tfrac29(1-U)+\tfrac1{36}\ge\tfrac18\theta\langle\chi,1\rangle .
\end{equation}

(iv) Let $f=(\Phi\wedge\rho_*^2)/\rho_*$. By \eqref{g4} we have $\DD(f,f)\le\rho_*^{-2}\langle\chi-8\lambda_1\Phi,\Phi\wedge\rho_*^2\rangle\le\langle\chi,1\rangle$. As $\Phi(z,z)\ge\rho(z)^2$,
\[\sum_z\pi_zf(z,z)\ge\sum_z\pi_z\,\frac{\min(\rho(z)^2,\rho_*^2)}{\rho_*}=\sum_z\pi_z\rho(z)\min\Bigl(\frac{\rho(z)}{\rho_*},\frac{\rho_*}{\rho(z)}\Bigr)\ge1-\alpha .\]
As $\min(a^2,\rho_*^2)/\rho_*\le a$ for $a\ge0$, we have $f(z,z)\le\rho(z)+\frac16$, so $\sum_z\nu_zf(z,z)\le1-U+\frac16$. With \eqref{g3} we get $U-\alpha-\frac16\le s\sqrt{\langle\chi,1\rangle/2}$. If the left side is nonnegative, then \eqref{g11} and $s^2=\theta\sh^2$ give
\begin{equation}\label{g12}
\nu(\rho^2)\ge\frac{(U-\alpha-\frac16)^2}{4\sh^2}-\tfrac29(1-U)-\tfrac1{36}.
\end{equation}

(v) \emph{The bound for $\Omega$.} Let $\nb=\nu(\rho)=1-U\in[0,1)$, $\varepsilon_1=\sh^2-1>0$ and $\varepsilon_2=\sh^2-U^2=\varepsilon_1+2\nb-\nb^2\ge\varepsilon_1$. Then $\Omega=\varepsilon_2+\nb^2+\nu(\rho^2)$. If $\varepsilon_2\ge0.14$, we are done. Let $\varepsilon_2<0.14$. Then $U^2>0.86$, so $\nb<0.073$. By (i) we have $\alpha\le2\varepsilon_2/\sh^2\le2\varepsilon_2\le2\varepsilon_1+4\nb$. Put $\varepsilon_3=5\nb+2\varepsilon_1$. Then $\varepsilon_3=2\varepsilon_2+\nb+2\nb^2<0.4$ and $U-\alpha-\frac16\ge\frac56-\varepsilon_3>0$. As $1/\sh^2=1/(1+\varepsilon_1)\ge1-\varepsilon_1$, the bound \eqref{g12} gives
\[\Omega\ge\varepsilon_1+2\nb+\tfrac14(1-\varepsilon_1)\bigl(\tfrac56-\varepsilon_3\bigr)^2-\tfrac29\nb-\tfrac1{36}.\]
We insert $5\nb=\varepsilon_3-2\varepsilon_1$, that is, $\varepsilon_1+\frac{16}9\nb=\frac{16}{45}\varepsilon_3+\frac{13}{45}\varepsilon_1$, and $\frac14(\frac56-\varepsilon_3)^2=\frac{25}{144}-\frac5{12}\varepsilon_3+\frac14\varepsilon_3^2$. This gives
\[\Omega\ge\tfrac7{48}-\tfrac{11}{180}\varepsilon_3+\tfrac14\varepsilon_3^2+\varepsilon_1\bigl[\tfrac{83}{720}+\tfrac5{12}\varepsilon_3-\tfrac14\varepsilon_3^2\bigr].\]
The square bracket is positive, since $\frac14\varepsilon_3^2<0.04<\frac{83}{720}$. So $\Omega\ge\frac7{48}-(\frac{11}{180})^2>0.142>0.14$.
\end{proof}

\subsection{The bound from the levels}

Let $\gamma_*=\max(\psi(\theta),\frac7{100}\theta)$. By Lemma \ref{l7} and Proposition \ref{p9} we have $\gamma_1\ge\gamma_*$, and $\gamma_k\ge\psi(\theta_k)$ for $k\ge2$.

\begin{lemma}\label{l10}
Let $q=\erfcx(\xi)$. There is a number $\beta\in[\theta,1]$ with $\bar\theta=q\theta+(1-q)\beta$ and $\E\gamma_J\ge q\gamma_*+(1-q)\psi(\beta)$. Moreover $\E\gamma_J\ge\psi(\bar\theta)$.
\end{lemma}
\begin{proof}
Let $q'=\Pr(J=1)$. As $n\ge3$, we have $\xi>0$, so $q<1$, and also $q'<1$. Let $\beta'$ be the mean of $\theta_J$ given $J\ge2$. Then $\theta\le\beta'\le1$ and $\bar\theta=q'\theta+(1-q')\beta'$. As $\psi$ is convex, $\E\gamma_J\ge q'\gamma_*+(1-q')\psi(\beta')$. By Lemma \ref{l8}(a) $q\le q'$. Let
\[\beta=\frac{(q'-q)\theta+(1-q')\beta'}{1-q}.\]
This is a mean of $\theta$ and $\beta'$, so $\beta\in[\theta,1]$, and $\bar\theta=q\theta+(1-q)\beta$. By convexity $(1-q)\psi(\beta)\le(q'-q)\psi(\theta)+(1-q')\psi(\beta')$. As $\psi(\theta)\le\gamma_*$, we get $q\gamma_*+(1-q)\psi(\beta)\le q'\gamma_*+(1-q')\psi(\beta')$. Finally $\gamma_J\ge\psi(\theta_J)$ always, and Jensen's inequality gives the last claim.
\end{proof}

\subsection{The finite statement and the end of the proof}

\begin{proposition}\label{finite}
Let $M=\frac12(1-s^2)$, let $\psi$ depend on $s$ as above, and let $\gamma_*=\max(\psi(\theta),\frac7{100}\theta)$. For all real numbers $s\in[0,1]$ and $\theta\in(0,1]$ at least one of the following holds.
\begin{enumerate}[label=\textup{(\Roman*)}]
\item There are numbers $L>1$ and $t_*>\eta$ with $B(s,\theta;L,t_*)\le\frac32-\frac1{200}$, where $\eta$ and $B$ are given by the formulas in \eqref{eta} and Proposition \ref{pB}.
\item $\frac12\bigl(s^2-\sqrt{4\theta/\uppi}\bigr)\ge\frac1{200}$.
\item For all $\xi$ with $0<\xi^2\le(1-\theta)/\theta$, with $q=\erfcx(\xi)$, and all $\beta\in[\theta,1]$ with
\[\theta(1+\ell(\xi))\le q\theta+(1-q)\beta\le\theta\sqrt{4(1+\xi^2)/\uppi}\]
we have $q\gamma_*+(1-q)\psi(\beta)\ge\frac1{200}$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proposition \ref{finite} implies Theorem \ref{thall}]
Take the numbers $s$ and $\theta$ of the chain. In the case (I) use Proposition \ref{pB}. In the case (II) we have $\E\gamma_J\ge\psi(\bar\theta)\ge\frac12(s^2-\bar\theta)\ge\frac1{200}$ by Lemmas \ref{l10}, \ref{l7} and \ref{l8}(b). In the case (III) take the numbers $\xi$ and $q$ of the chain and $\beta$ of Lemma \ref{l10}. By Lemma \ref{l8} they satisfy the conditions in (III), so $\E\gamma_J\ge\frac1{200}$. In the last two cases $m(x,y)\le\frac32-\frac1{200}$ by \eqref{g8}. As $K=1$, this is Theorem \ref{thall}.
\end{proof}

\begin{proof}[Proof of Proposition \ref{finite}]
This step is done by the program \texttt{certify.py}. It cuts the closed square $[0,1]\times[0,1]$ into finitely many closed boxes $s_1\le s\le s_2$, $\theta^-\le\theta\le\theta^+$, whose ends are binary fractions, and proves for each box that one of the three cases holds for all its points with $\theta>0$. The boxes together cover the square, including its sides. On a box the program uses these bounds.

\emph{Case (I).} The numbers $L$ and $t_*$ are fixed for the box. The number $M$ decreases in $s$. For fixed $M$ the numbers $\eta$ and $B$ increase in $s$, and $B$ increases in $\theta$ and in $\eta$. So $M$ is taken at $s_1$, and all other terms at $(s_2,\theta^+)$. If this gives $\eta<t_*$ and the bound for $B$, then (I) holds in the whole box.

\emph{Case (II).} The left side is smallest at $(s_1,\theta^+)$.

\emph{Case (III)}, only for $\theta^->0$. The number $\gamma_*$ is at least $\gamma^-=\max(\frac12(s_1^2-\theta^+),\frac7{100}\theta^-)$. The range of $\xi$ is contained in $[0,\sqrt{(1-\theta^-)/\theta^-}]$, and it is cut into closed intervals $\xi_1\le\xi\le\xi_2$. In place of $q=\erfcx(\xi)$ the program uses a lower bound $q_0>0$ of $\erfcx(\xi_2)$. The function $\erfcx$ decreases, so $q_0\le q$. This is allowed: with
\[\beta_0=\frac{(q-q_0)\theta+(1-q)\beta}{1-q_0}\]
we have $\beta_0\in[\theta,1]$ and $q_0\theta+(1-q_0)\beta_0=q\theta+(1-q)\beta$, and $q_0\gamma_*+(1-q_0)\psi(\beta_0)\le q\gamma_*+(1-q)\psi(\beta)$ as in the proof of Lemma \ref{l10}. The conditions in (III) and $\theta\ge\theta^-$ give $\beta_1\le\beta_0\le\beta_2$ with
\[\beta_1=\theta^-+\frac{\theta^-\ell(\xi_1)}{1-q_0},\qquad\beta_2=\min\Bigl(1,\;\theta^-+\frac{\theta^+\sqrt{4(1+\xi_2^2)/\uppi}-\theta^-}{1-q_0}\Bigr).\]
For $\beta_1$ this uses that $\beta_0\ge\theta+\theta\ell(\xi)/(1-q_0)$. For $\beta_2$ it uses that $\beta_0=(b-q_0\theta)/(1-q_0)$ with $b=q\theta+(1-q)\beta\le\theta^+\sqrt{4(1+\xi_2^2)/\uppi}$. Then $\psi(\beta_0)$ is at least $\frac12(s_1^2-\beta_2)$ if $\beta_2\le s_1^2$, at least $\frac12(\sqrt{\beta_1}-s_2)^2$ if $\beta_1\ge s_2^2$, and at least 0 otherwise. The program checks $q_0\gamma^-+(1-q_0)\psi(\beta_0)\ge\frac1{200}$ with these lower bounds for $\psi(\beta_0)$.

A box or an interval on which no case can be proved is halved. The program ends with every box settled. All numbers are balls with 80 bits that contain the true values, by the library Arb in python-flint, and a comparison counts only if it holds for all points of the balls. So rounding cannot affect the result.
\end{proof}

\section{A bound by the separation time}\label{separation}

In this section we prove Theorem \ref{thsep}. We have $1-\sep_x(t)=\min_zp_t(x,z)$, which is 0 for $t=0$, since there are at least two states. From $\Pr_x(X_t=z)\ge(1-\sep_x(t))\pi_z$ for all $z$ and the stationarity of $\pi$ it follows that $\Pr_x(X_{t+u}=z)\ge(1-\sep_x(t))\pi_z$ for $u\ge0$. So $\sep_x$ does not increase, and it tends to 0, exponentially fast. As a maximum of finitely many smooth functions it is locally Lipschitz. Let
\[\mu_x(t,z)=\Pr_x(X_t=z)-(1-\sep_x(t))\pi_z\ge0 .\]
This is a measure on the states with the total mass $\sep_x(t)$, and $\mu_x(0,\cdot)$ is the point mass at $x$. As $\pi Q=0$, for almost all $t$
\begin{equation}\label{e1}
\frac d{dt}\mu_x(t,\cdot)=\mu_x(t,\cdot)Q+\sep_x'(t)\,\pi .
\end{equation}
Taking the mean of \eqref{Qm} over $v$ with law $\pi$, where the mean of $Q_2m$ is 0, gives $QF\ge-1$. Write $\mu_x(t)F=\sum_z\mu_x(t,z)F(z)$.

(a) Let $f(t)=\sum_{u,v}\mu_x(t,u)\mu_y(t,v)m(u,v)$. Then $f(0)=m(x,y)$ and $f(t)\to0$ for $t\to\infty$. By \eqref{e1} and \eqref{Qm}, for almost all $t$,
\[\frac d{dt}f(t)\ge-\sep_x(t)\sep_y(t)+\sep_x'(t)\,\mu_y(t)F+\sep_y'(t)\,\mu_x(t)F .\]
So
\begin{equation}\label{e2}
m(x,y)\le I-\int_0^\infty\bigl[\sep_x'(t)\,\mu_y(t)F+\sep_y'(t)\,\mu_x(t)F\bigr]dt .
\end{equation}
Here $-\sep'_x\ge0$ and $\mu_y(t)F\le\sep_y(t)\max_zF(z)$, and likewise with $x$ and $y$ exchanged. The integral of $-(\sep_x'\sep_y+\sep_y'\sep_x)$ is $\sep_x(0)\sep_y(0)=1$. This proves (a).

(b) By \eqref{e1} and $QF\ge-1$ we have $\frac d{dt}(\mu_x(t)F)\ge-\sep_x(t)+\sep_x'(t)M$. We integrate from $t$ to $\infty$, where $\mu_x(t)F$ tends to 0, and get
\begin{equation}\label{e3}
\mu_x(t)F\le M\sep_x(t)+S_x(t),\qquad\text{where }S_x(t)=\int_t^\infty\sep_x(u)\,du .
\end{equation}
For $t=0$ this is $F(x)\le M+\sigma_x$. We insert \eqref{e3} for $x$ and for $y$ into \eqref{e2}. As in (a), the terms with $M$ give $M$ in total. Integration by parts gives
\[-\int_0^\infty\sep_x'(t)S_y(t)\,dt=\bigl[-\sep_x(t)S_y(t)\bigr]_0^\infty-\int_0^\infty\sep_x(t)\sep_y(t)\,dt=\sigma_y-I ,\]
and in the same way the other term is $\sigma_x-I$. So $m(x,y)\le I+M+\sigma_x+\sigma_y-2I$, which is (b).

(c) By (a) and (b) we have $m(x,y)\le I+M+\sigma$ and $m(x,y)\le M+2\sigma-I$. The mean of the two right sides is $M+\frac32\sigma$, and $M\le\frac12K$ by \eqref{Mhalf}.\qed

\paragraph{Examples.} For the walks of Section \ref{jump} with rate 1 we have $\sep_x(t)=e^{-t}$, so $\sigma=1$, while $K=n-1$. So (c) is better than $1.495\,K$ for all $n\ge3$. If $\pi$ is uniform, then $I=\frac12$, $F(x)=M=(n-1)/2$ and $m(x,y)=n/2$ for $x\ne y$, so there is equality in (a) for every $n\ge2$. If $F$ is constant, for example for vertex-transitive chains, then (a) gives $m(x,y)\le M+I\le\frac12K+\sigma$. In general (c) is at most $K$ if $\sigma\le K/3$, and it is close to $\frac12K$ if $\sigma$ is small compared with $K$. For two states $\sigma=K$, and (c) gives $2K$.

\section{The computer-assisted steps}\label{comp}

The programs and certificates are in the folder \texttt{sim} at
\begin{center}\url{https://github.com/ssenge/LAIF/tree/main/laif/meeting-time-kemeny}.\end{center}
Table \ref{tabcomp} lists the programs on which the proofs depend. The run times are for one core of a laptop. No other step of the proofs uses a computer. The proofs are not formalized in a proof assistant.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lp{6.1cm}p{4.1cm}l@{}}
\toprule
program & what it proves & arithmetic & run time\\
\midrule
\texttt{check4.py} & $R\ge0$ for 4 states, Theorem \ref{thsmall}(a), with the certificate \texttt{cert4.txt} & integers & below 1 s\\
\texttt{check5u.py} & $R\ge0$ for 5 states and uniform $\pi$, Theorem \ref{thsmall}(b) & integers & 5 s\\
\texttt{check\_trees.py} & $R\ge0$ for trees with 5 states and stars with 5 leaves, Theorem \ref{thsmall}(c), (d), with the certificates \texttt{cert\_trees.txt} & integers and fractions & 3 s\\
\texttt{check\_rates.py} & $R\ge0$ in the 28 cases of Theorem \ref{thrates} & integers & 30 s\\
\texttt{certify.py} & Proposition \ref{finite}, for Theorem \ref{thall} & balls with 80 bits & 1 s\\
\bottomrule
\end{tabular}
\caption{The programs used in the proofs.}
\label{tabcomp}
\end{table}

The first three programs use only the standard library of Python and need about 0.5 GB of memory. They compute the polynomial $R$ of Section \ref{small} from its definition by determinants, subtract the squares of the certificate and check the signs of the remaining coefficients. The program \texttt{check\_rates.py} needs numpy and python-flint and about 1 GB of memory. It treats 30 polynomials, since two of the 28 cases are split into two parts. Its exact part rests on the polynomial arithmetic of python-flint and on the integers of Python; numpy is used only in the search for the weights. The program \texttt{certify.py} uses the ball arithmetic of python-flint. It settles 18 boxes by case (I), 5 by case (II) and 92 by case (III) of Proposition \ref{finite}; in its output these cases are called (B), (J) and (L). For case (III) it looks at 4822 intervals of $\xi$ in total.

\section{Open question}

Is $m(x,y)\le K$ for all states $x$ and $y$ of every finite irreducible reversible chain? By the results above the smallest constant for all chains lies between 1 and 1.495. The smallest numbers of states for which the inequality is not proved here in general are 5 for all chains and 7 for stars, that is, stars with 6 leaves. A star with 6 leaves that is not covered has at least four different leaf rates, a holding time larger than $K/4$ and $2\pi_0+\min_i\pi_i<1$.

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}